\documentclass[11pt,a4paper]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=160mm,textheight=241mm,headheight=14pt,headsep=7mm,footskip=11mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype,tikz,fancyhdr}
\definecolor{ink}{HTML}{18384A}
\definecolor{teal}{HTML}{006A66}
\definecolor{rust}{HTML}{A3491B}
\usepackage[colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal]{hyperref}
\hypersetup{pdftitle={Coupling Signs and Update Frequencies in Ising Glauber Dynamics},
 pdfauthor={Yusuke Watanabe},pdfsubject={Choosing sites for single-site heat baths}}
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{problem}[theorem]{Problem}
\numberwithin{equation}{section}
\DeclareMathOperator{\Var}{Var}

\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\atanh}{arctanh}

\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\HH}{\mathcal H}

\newcommand{\tu}{T_{\mathrm{u}}}
\newcommand{\topt}{T_*}
\newcommand{\trel}{T_{\mathrm{rel}}}
\newcommand{\one}{\mathbf 1}
\newcommand{\eps}{\epsilon}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\fontsize{19}{22}\selectfont\bfseries\color{ink}Coupling Signs and Update Frequencies\\[3pt]
in Ising Glauber Dynamics\par}
\medskip
{\large Yusuke Watanabe}
\end{center}
\begin{abstract}
Changing only the coupling signs in an Ising model can move the region
that needs frequent updates. We quantify the value of the signs to
the schedule designer. The heat bath always uses the true couplings.

We construct \(K\asymp n^{1/3}/(\log n)^{2/3}\) zero-field models on
one connected cubic graph with \(n\) vertices. They have identical
coupling magnitudes and single-site influences. With one of \(R\le K\)
messages about the signs, the minimax expected number of updates
to mix in total variation is of order \(\lceil K/R\rceil n\log n\).
The lower bound allows any random schedule chosen in advance.
Independent site choices with fixed frequencies attain this order.

Given the signed graph alone, power iteration on a shifted Bethe
Hessian finds update frequencies in \(O(n\log n)\) operations.
With high probability they give \(O(n\log n)\) mixing time on this
family. We give conditions under which one spectral direction yields
a relaxation time within a constant factor of optimal. On a second
family the lowest eigenvector misses a slow region. Using two
directions restores the optimal order of the mixing time.
\end{abstract}
\section{Introduction}

In Ising Glauber dynamics the schedule determines which spin to
update. The heat bath draws its new value using the true signed
couplings. We restrict only the information available to the designer
who chooses the schedule before sampling.

Consider the ring in Figure~\ref{fig:ring}. It consists of identical
graphs called \emph{modules}. Each has two vertices of degree two,
its \emph{ports}, and all other vertices have degree three. Joining
the second port of each module to the first port of the next makes
the whole graph cubic.

Set the field to zero and take \(|\tanh J_e|=1/2\) on every edge.
Choose one module and make all its internal couplings positive.
We call this the \emph{aligned module}. All remaining couplings are
negative. In every other module an odd cycle prevents the spins from
satisfying all the edges at once.

In both panels, flipping a neighbour changes the conditional
probability of a plus spin by at most \(1/2\). This maximum is attained
on every edge. A designer given the graph, the coupling magnitudes
and the full matrix of these influences sees identical inputs.
One bit distinguishes the two panels. Theorem~\ref{thm:information}
quantifies the cost of partial information when any of \(K\) modules
can be the one that needs frequent updates.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small,
  negative edge/.style={draw=rust,line width=.8pt,dash pattern=on 2.3pt off 1.5pt},
  positive edge/.style={draw=teal,line width=1.3pt}]
\foreach \offset/\hot in {0/2,7.9/4}{
\begin{scope}[xshift=\offset cm]
\foreach \i/\x/\y/\ang in
 {1/-1.15/1/0,2/1.15/1/0,3/2.58/0/-90,
  4/1.15/-1/180,5/-1.15/-1/180,6/-2.58/0/90}{
  \begin{scope}[shift={(\x,\y)},rotate=\ang]
  \coordinate (in\i) at (-.52,0);
  \coordinate (out\i) at (.52,0);
  \ifnum\i=\hot\relax
    \fill[teal!10] (0,0) ellipse (.69 and .47);
    \tikzset{internal/.style={positive edge}}
  \else
    \tikzset{internal/.style={negative edge}}
  \fi
  \draw[internal] (-.52,0)--(0,.32)--(.52,0)--(0,-.32)--cycle
    (0,.32)--(0,-.32);
  \foreach \v in {(-.52,0),(0,.32),(.52,0),(0,-.32)}
    \fill[ink] \v circle (1.65pt);
  \node[ink] at (0,.64) {\(\i\)};
  \end{scope}
}
\draw[negative edge,shorten <=1.65pt,shorten >=1.65pt] (out1)--(in2);
\draw[negative edge,shorten <=1.65pt,shorten >=1.65pt] (out4)--(in5);
\foreach \a/\b/\start/\finish in {2/3/0/90,3/4/-90/0,5/6/180/-90,6/1/90/180}
  \draw[negative edge,shorten <=1.65pt,shorten >=1.65pt]
     (out\a) to[out=\start,in=\finish] (in\b);
\node[ink] at (0,0) {Aligned module \(\hot\)};
\end{scope}}
\end{tikzpicture}
\caption{Two sign patterns on the same graph. Solid edges are positive
and dashed edges negative. Each numbered diamond is \(K_4\) with one
edge removed. Theorem~\ref{thm:information} uses larger modules with
the same two ports.}
\label{fig:ring}
\end{figure}

\subsection{The choice of sites}
Let \(G=(V,E)\) be a finite simple graph on \(n\ge2\) vertices. We sample
\[
 \mu(\sigma)\ \propto
 \exp\left(\sum_{ij\in E}J_{ij}\sigma_i\sigma_j+\sum_{i\in V}h_i\sigma_i\right),
 \qquad \sigma\in\{-1,1\}^V ,
\]
with finite real parameters. An update at \(i\) draws from the
conditional law of \(\sigma_i\) given all other spins.

For a strictly positive probability vector \(p\), choose sites
independently from \(p\). Write \(T(p)\) for the number of individual
updates to reach total variation distance at most \(1/4\) from
stationarity from the worst initial state. Let \(\tu=T(\one/n)\),
\(\topt=\inf_p T(p)\), and let \(\trel(p)\) be the reciprocal spectral
gap. All logarithms are natural unless a base is displayed. The signs
\(\lesssim\) and \(\asymp\) allow fixed multiplicative constants.
These may depend on the fixed bounds in the hypotheses.

\paragraph{Information available before sampling.}
The designer knows the list of \(K\) candidate models. An encoder
who knows which model is in use sends one of \(R\) possible messages.
For the ring, \(R=1\) gives no clue to the location and \(R=K\)
allows the encoder to name the aligned module.

After receiving the message, the designer chooses a finite sequence
of sites, called a \emph{word}. The encoder and designer can use
private and shared randomness independent of the model index.
The length and order of the word may thus be random, independently
of the initial spins and heat-bath draws.

For every model and every start, require the final law, averaged over
the message and word, to be within total variation distance \(1/4\)
of equilibrium. Let \(L_R\) be the infimum over valid protocols of the
largest expected word length among the \(K\) models. We count only
updates, so the designer can use unlimited computation.

\begin{mainthm}[The value of edge signs]\label{thm:information}
For each sufficiently large multiple \(m\) of four put
\(K=\lfloor\sqrt m/\log m\rfloor\) and \(n=mK\). There are \(K\)
zero-field models on the same labelled connected cubic graph with
\(|\tanh J_e|=1/2\) throughout and identical exact Dobrushin influence
matrix \(A_G/2\), where \(A_G\) is the adjacency matrix. Uniformly for
\(1\le R\le K\),
\[
 L_R\asymp \lceil K/R\rceil n\log n .
\]
For each member, \(\tu\asymp K n\log n\) and \(\topt\asymp n\log n\).
Even allowing arbitrary advance words for that member gives order
\(n\log n\). From the signed graph alone the algorithm below finds
frequencies attaining this order with probability at least \(1-n^{-a}\)
for any fixed \(a\ge1\).
\end{mainthm}

Thus a designer given the influence matrix, the graph and the
magnitudes alone faces a worst-case cost larger by a factor of order
\(K\asymp n^{1/3}/(\log n)^{2/3}\). A message of \(\lceil\log_2 K\rceil\)
bits suffices for constant-factor optimality and \(\log_2 K-O(1)\)
bits are necessary. This is a worst-case statement about one common
design rule. On a fixed instance one could simply guess the correct
module. Given the signs and the module boundaries, one can locate it
by checking sign products around fundamental cycles.

\paragraph{Why the cost depends on the number of messages.}
In the sign convention of Figure~\ref{fig:ring}, the total spin of
the aligned module in Theorem~\ref{thm:information} has variance of
order \(m^{3/2}\). Mixing requires at least that many visits to this
module, up to a constant factor. If a message leaves several possible
locations, visits to one cannot count towards the others.
Section~\ref{sec:information} makes this argument precise for random
messages and schedules. For the upper bound we show that sampling
uniformly half the time suffices to control the other modules.

\subsection{A scan from the signed graph}
Write \(\eps_{ij}=\operatorname{sign}(J_{ij})\) on nonzero edges,
and put \(A^\eps_{ij}=\eps_{ij}\) there and zero off the graph.
On a regular graph of degree \(d\ge3\) with nonzero couplings, we use
the zero-magnetisation comparison Bethe Hessian \(B\) of Section~\ref{sec:comparison}
with \(s_e=1/(d-1)\) on every edge. By \eqref{eq:lap},
\[
 B=\frac{d-1}{d(d-2)}(dI-A^\eps),\qquad
 P=I-\frac{d-2}{2(d-1)}B=\tfrac12(I+A^\eps/d).
\]
The top eigenspace of \(P\) is the bottom eigenspace of \(B\).
In all preprocessing guarantees, \(a\ge1\) is an arbitrary fixed constant.
Start with independent standard normal entries, apply \(P\)
\(\lceil C_a\log(2n)\rceil\) times, normalise to a unit vector \(y\)
and use
\begin{equation}\label{eq:p}
                 p_i=\frac1{2n}+\frac{y_i^2}{2}.
\end{equation}
Use the uniform distribution if the result vanishes. Preprocessing
uses \(O_a(n\log n)\) operations and \(O(n)\) storage for fixed \(d\).
Real arithmetic and normal draws have unit cost. The constants in the
iteration count may depend on the fixed structural bounds. For
\(X\subset V\) write
\[
 x^\top L_X^\eps x=\sum_{ij\in E(X)}(x_i-\eps_{ij}x_j)^2 ,
\]
where only internal edges are counted. Write \(L_X^+\) for the ordinary
Laplacian. A change of spin coordinates \(\sigma_i\mapsto\eta_i\sigma_i\)
multiplies \(J_{ij}\) by \(\eta_i\eta_j\) and \(h_i\) by \(\eta_i\).
It conjugates every update kernel, preserving the worst-start distance
for each word. If \(D_\eta=\diag(\eta_i)\), the power iteration
matrix becomes \(D_\eta P D_\eta\). Reversing the starting vector
as well gives exactly the same \(p\). With a fresh Gaussian start
the law of \(p\) is unchanged.

The following theorem states both what the matrix can detect and
what must still be supplied by a variance estimate. The signed
quadratic form detects a region \(U\). Its susceptibility \(k\)
determines how much that detection is worth.

\begin{mainthm}[One region]\label{thm:one}
Let \(d\ge3\) be fixed, \(G\) be \(d\)-regular and
\(0<|\tanh J_e|\le1/(d-1)\). Suppose \(V=U\sqcup F\),
\(m=|U|\ge2\), \(F\ne\varnothing\), with fixed \(b,\gamma>0\).
Assume
\begin{enumerate}
\item at most \(b\) edges cross the partition and
\(\lambda_2(L_U^+)\ge\gamma\), with eigenvalues in increasing order,
\item after a spin reversal at most \(b\) internal edges of \(U\)
are negative, and \(\sum_{U}|h_i|\le b\),
\item \(L_F^\eps\succeq\gamma I\).
\end{enumerate}
In the free, zero-field model on \(U\) with couplings \(|J_e|\), write
\(mk=\Var(\sum_{i\in U}\sigma_i)\) and \(\ell=\log(2+m/k^2)\).
With probability at least \(1-n^{-a}\) in preprocessing,
\begin{align}
 \trel(p)&\asymp \inf_{p'}\trel(p')\asymp n+mk,\label{eq:rel}\\
 \tu&\asymp n\log(2n)+nk\ell,\label{eq:u}\\
 n+m\log(2m)+mk\ell&\lesssim \topt\le T(p)
                  \lesssim n\log(2n)+mk\ell .\label{eq:opt}
\end{align}
The deterministic comparisons are independent of preprocessing.
\end{mainthm}

Neither the partition nor the spin reversal nor \(k\) is an input.
The total variation bounds match when \(mk\ell\gtrsim n\log n\)
or \(m\gtrsim n\). We leave the gap in \eqref{eq:opt} explicit.
A single eigenvector has a different limitation.

\begin{mainthm}[A second direction can be essential]\label{thm:two}
On a sequence of connected cubic graphs at zero field with
\(|\tanh J_e|=1/2\), every spin reversal leaves linearly many edges of
each sign. For any exact unit bottom eigenvector of \(3I-A^\eps\),
let \(p^{(1)}\) be \eqref{eq:p} with that vector.
Let \(p^{(2)}_i=1/(2n)+\Pi_{ii}/4\) for the projection onto the two
bottom directions. Then
\[
 \tu\asymp T(p^{(1)})\asymp n(n\log n)^{1/3},
 \qquad T(p^{(2)})\asymp\topt\asymp n\log n.
\]
\end{mainthm}

Section~\ref{sec:information} proves the information lower bound and
analyses the influence objective. Sections~\ref{sec:comparison}
and~\ref{sec:allocation} give the signed covariance and entropy
comparisons. Section~\ref{sec:construction} completes
Theorem~\ref{thm:information}. Section~\ref{sec:lower} proves the
logarithmic lower bounds in Theorem~\ref{thm:one}.
Section~\ref{sec:walks} treats ferromagnets as a comparison case
where all signs agree. Section~\ref{sec:several} returns to mixed
signs and proves Theorem~\ref{thm:two} using several directions.
Section~\ref{sec:experiments} reports experiments and
Section~\ref{sec:open} states open problems.

\subsection{Relation to earlier work}

\paragraph{Information available to the designer.}
Roch \cite[Propositions 3--4]{Roch} optimises relaxation bounds over
site probabilities. Mitliagkas and Mackey \cite{MM} use worst
conditional influences to design finite, possibly time-dependent
schedules. On our family even the \emph{exact} influence matrix is
identical for all placements. Theorem~\ref{thm:information} quantifies
the cost of this ambiguity for every advance schedule and the benefit
of each additional bit about the signs.

Chimisov, \L atuszy\'nski and Roberts \cite[Section 3]{CLR} optimise
a pseudo-spectral gap using the inverse covariance. Equilibrium
samples can reveal the placement, so the information lower bound
does not apply to a designer given such samples. Under Theorem~\ref{thm:one}, the signed scan
achieves a constant fraction of the best pseudo-gap available to a
designer with the exact covariance (Corollary~\ref{cor:pseudo}).
Section~\ref{sec:experiments} compares the two designs using both
a population covariance and a pilot estimate.

\paragraph{From a spectral subspace to update frequencies.}
Atay and Liu \cite[arXiv version, Theorems 4.1 and 5.1]{AL}
relate the low eigenvalues of the normalised signed Laplacian to
sets with small boundary and few internal inconsistencies after
spin reversal. On a \(d\)-regular graph their operator is
\(I-A^\eps/d\). Given a subspace, the probability formula also has
a precedent. For an orthogonal projection \(\Pi\) of rank \(r>0\),
the normalised leverage scores are \(\Pi_{ii}/r\). Mixing them
equally with the uniform distribution gives the shrinkage sampling
probabilities of Ma, Mahoney and Yu \cite[eq.~(10)]{MMY}, developed
for least squares. This gives \eqref{eq:p} for \(\Pi=yy^\top\) and
\eqref{eq:multi-scan} for several directions.

The dynamical step is to show which subspace suffices and how visits
to it control the time to equilibrium. Theorem~\ref{thm:one} bounds
relaxation and worst-start mixing for the resulting scan.
Theorem~\ref{thm:two} isolates the cost of missing one direction,
even when the first eigenvector is known exactly.

Bethe Hessians enter susceptibility bounds in the ferromagnetic
regime \cite[Theorem 2.2 and Corollary 2.3]{SKZ}.
Non-backtracking matrices and Bethe Hessians also appear in mixing
bounds for homogeneous models \cite[Theorem 2.2]{Ef} and sparse
random spin glasses \cite[Definition 3.22 and Lemma 3.23]{LMRW}.
Here we use a comparison Hessian at zero magnetisation to design a
scan for a given graph. Its small eigenvalues locate candidates for
slow fluctuations. Lower bounds still need the actual variance.

Our earlier paper \cite{LYG} gives the extremal speedup at a prescribed
Lee--Yang zero for ferromagnets. The order \(n^{1/3}/(\log n)^{2/3}\)
already occurs there. Section 11 of that paper uses local
susceptibilities, and Appendix B gives a procedure based on walk
survival times that needs no equilibrium data. Section~\ref{sec:walks}
below compares that procedure with counting visits along walks.
We use the ferromagnetic estimates of \cite{LYG}, including its
sitewise entropy inequality at the tree threshold, under the
hypotheses stated in Section~\ref{sec:comparison}. The new information
comparison concerns different signs on identical edges and allows
random schedules chosen before sampling.

\section{Information available to the scan designer}\label{sec:information}

\subsection{The cost of visiting the right set}

\begin{lemma}\label{lem:budget}
Let \(\mu_j\), \(1\le j\le K\), be strictly positive binary laws on the
same sites. For pairwise disjoint sets \(U_j\), choose functions
\(f_j=\sum_{i\in U_j}a_{ji}\sigma_i\) with \(|a_{ji}|\le1\).
Write \(V_j=\Var_{\mu_j}f_j\). In the message model of
Theorem~\ref{thm:information},
\[
 L_R\ge c\max\left\{\max_j V_j,\ \frac{1}{R}\sum_j V_j\right\}
\]
for a universal \(c>0\).
\end{lemma}
\begin{proof}
Let \(L\) be the largest expected length of a valid protocol, assumed
finite. Replace every word longer than \(8L\) by the empty word.
The worst row distance for each member is now at most \(3/8\).
Fix \(j\), suppress it and let \(Q\) be the average truncated kernel.
Each word preserves \(\mu\). The row diameter of \(Q\) is at most
\(3/4\), hence so is that of \(Q^*Q\). The latter contracts the
oscillation of functions by \(3/4\). Applying this to its nonconstant
eigenfunctions gives \(\|Qf\|_2\le\sqrt{3/4}\|f\|_2\) for centred \(f\).

We recall the projection argument of \cite[Lemma 3.2]{LYG}, related
to the scan comparison in \cite{Kwon}. Each heat bath \(P_i\) is a
conditional expectation, hence an orthogonal projection in \(L^2(\mu)\).
For a word \(w\), apply its projections to \(g_0=f\) in operator order,
obtaining \(g_s=P_{i_s}g_{s-1}\) and finally \(Q_w f\).
Then
\begin{align*}
 \ip f{(I-Q_w)f}
 &=\sum_s\ip{(I-P_{i_s})f}{(I-P_{i_s})g_{s-1}}\\
 &\le\left(\sum_s\|(I-P_{i_s})f\|_2^2\right)^{1/2}
       \left(\|f\|_2^2-\|Q_w f\|_2^2\right)^{1/2}.
\end{align*}
For \(f=f_j-\E f_j\) the first sum is at most \(N_j(w)\), the
number of visits to \(U_j\). Average and apply Jensen to obtain
\(\E_j N_j\ge(1-\sqrt{3/4})^2 V_j\). This bound also holds for the
untruncated word by monotonicity of counts.

Condition on the shared randomness and draw a potential truncated
word \(w_r\) for each report \(r\) using the receiver's private
randomness. These words are common to all candidates. The conditional
probability of each report is at most one, so for truncated counts
\[
 \sum_j\E_j N_j\le \E\sum_{r=1}^R\sum_j N_j(w_r)
            \le \E\sum_{r=1}^R |w_r|\le8RL .
\]
Also \(\E_j N_j\le L\) individually. Truncation permits even rare
reports with large conditional expected lengths.
\end{proof}

\subsection{An influence objective outside the contracting regime}

Let \(C_{ij}\) be the maximum change in the conditional probability of
a plus at \(i\) on flipping \(j\), and \(C_{ii}=0\). With
\(J=|J_{ij}|\) and \(h\) the contribution from the other neighbours
and the field, the change is
\[
 \tfrac12|\tanh(h+J)-\tanh(h-J)|\le\tanh J .
\]
On a cubic graph at zero field with common magnitude the two other
neighbours can cancel exactly. Thus \(C=t A_G\) with \(t=\tanh J\)
for every signing.

For full-state weights equal to one, the Dobrushin variation of
\cite[Definition 7]{MM} is \(\one^\top b_T\) for
\[
 b_0=\one,\qquad r_s=(C-I)b_s,\qquad
 b_{s+1}=b_s+\diag(q_{s+1})r_s
\]
and site distributions \(q_1,\ldots,q_T\). The following statement
also applies to nonnegative upper bounds \(C\) with zero diagonal.

\begin{proposition}\label{prop:dogs}
If \(C\one>\one\) coordinatewise and \(T\ge2\), the minimum
variation is \(n+\min_i(r_0)_i\). Every minimiser repeats a single
site of minimum row sum for the entire horizon.
\end{proposition}
\begin{proof}
Since \(r_{s+1}=(I-\diag q_{s+1})r_s+C\diag(q_{s+1})r_s\),
the residuals are nonnegative. The first step already costs at least
\(\min_i(r_0)_i\). Equality requires zero increment on the second
step, so some coordinate of \(r_1\) vanishes. At that coordinate
\(q_1(i)=1\) since \(r_0>0\). Conversely this choice sets just the
\(i\)th residual to zero. Only repeating \(i\) keeps the sum constant.
\end{proof}

With equal row sums greater than one, one backward pass of
\cite[Algorithm 2]{MM} from uniform probabilities gives this word.
Before the pass the residuals are positive multiples of \(\one\).
After selecting \(i\) at the last step the backward weight at \(i\)
is zero and all others remain positive. The coordinate score is the
product of this weight and the forward residual. Each preceding step
therefore selects \(i\) again. For systematic initialisation the
previously updated site has zero residual at the last decision.
Choosing it and retaining the suffix site in ties also gives a
constant word. Such a word leaves \(n-1\) spins untouched. Choosing
their least likely initial assignment gives distance at least
\(1-2^{-(n-1)}\). We use the untruncated objective, since clipping it at one makes
all words tie. The bound being optimised exceeds one in this
regime. The contraction assumption in \cite[Proposition 9]{MM} is
absent. The information lower bound of Lemma~\ref{lem:budget}
also applies to designs that avoid this degeneracy.

\section{A signed comparison for every field}\label{sec:comparison}

We give a covariance estimate which keeps the signs along paths.
Write \(t_e=|\tanh J_e|\) and assign arbitrary signs to zero edges.
Throughout this section degrees are bounded. On each orientation
of an edge use the same comparison weight \(t_e\le s_e\le s_+<1\).
For an arc \(e\), let \(o(e),h(e),\bar e\) be its tail, head and
reversal. Write \(e\leadsto f\) for continuation without immediate
reversal. Suppose for a fixed \(A\) there are arc weights satisfying
\begin{equation}\label{eq:nb}
 1\le r_e\le A,\qquad \sum_{f:e\leadsto f}s_f r_f\le r_e,\qquad
                   \sum_{o(e)=i}s_e r_e\le A .
\end{equation}
The inequalities persist on subgraphs. Define the comparison
Bethe Hessian at zero magnetisation by
\[
 u_e(x)=\frac{x_{h(e)}-\eps_e s_e x_{o(e)}}{1-s_e^2},\qquad
 (Bx)_i=x_i-\sum_{o(e)=i}\eps_e s_e u_e(x).
\]
This is a symmetric matrix evaluated with edge correlations
\(\eps_e s_e\). The definition requires no solution of a message
equation in an external field.

\begin{proposition}\label{prop:cov}
For every field and after any pinning, let \(\Sigma\) be the
covariance with rows and columns of fixed spins set to zero. Under
\eqref{eq:nb}, with \(K_0=1+A/(1-s_+)\),
\[
 B\succeq0,\qquad \|\Sigma B\|_{\infty\to\infty}\le K_0,\qquad
       \Sigma^{1/2}B\Sigma^{1/2}\preceq K_0 I.
\]
If \(B\succ0\) then \(\Sigma\preceq K_0B^{-1}\). In all cases, for
the resulting law \(\pi\) and \(\nu\ll\pi\),
\[
 z^\top Bz\le 2K_0 D(\nu\Vert\pi),\qquad
 z=\E_\nu\sigma-\E_\pi\sigma .
\]
\end{proposition}
\begin{proof}
First scale \(s_e\) by a common \(\alpha\in(0,1)\). For a vector in
the kernel, expanding at the head of \(e\) gives
\(u_e=\sum_{e\leadsto f}\eps_f\alpha s_f u_f\), with \(u\) also
defined at scale \(\alpha\). The maximum of \(|u_e|/r_e\) is at most
\(\alpha\) times itself. Thus all \(u_e\) and then \(x\) vanish.
Continuity from the identity at \(\alpha=0\) proves semidefiniteness.

For a free root \(i\), eliminate it and write its effective field
as half the log ratio of its two spin weights. In the graph with \(i\)
deleted, the two partition functions in this ratio have neighbouring
fields shifted by \(+J_{ij}\) and \(-J_{ij}\). Change these fields one
at a time in a fixed order. The contribution of neighbour \(j\) to
the effective field is
\(\atanh(\tanh J_{ij}\tanh H_j)\), with \(H_j\) its effective field
in the smaller graph and the other shifts already chosen. The
derivative with respect to \(H_j\) has sign \(\eps_{ij}\) and magnitude
at most \(t_{ij}\). Fixed neighbours contribute constants.
Iterating the chain rule and differentiating the root mean gives
\[
 \Sigma_{ij}=\sum_{\gamma:i\to j}\eps(\gamma) a(\gamma),\qquad
 a(\varnothing)=\Var_\pi\sigma_i,\qquad
       0\le a(\gamma e)\le s_e a(\gamma).
\]
Here \(\gamma\) is vertex-simple and \(\eps(\gamma)\) is its sign
product. The empty path is at \(i\). Give any forbidden extension
zero weight.

For nonempty \(\gamma\) ending in \(f\), write
\((Bx)_{h(f)}=u_f(x)-\sum_{f\leadsto e}\eps_e s_e u_e(x)\).
Expansion at all endpoints gives the exact cancellation
\[
 (\Sigma Bx)_i=a(\varnothing)x_i-
 \sum_{\gamma,e}\eps(\gamma)\eps_e
                [s_e a(\gamma)-a(\gamma e)]u_e(x).
\]
Use all outgoing arcs at the root and all non-backtracking continuations
elsewhere. Multiplying the bracket by \(r_e\) and summing costs at most
\(A a(\varnothing)\) by \eqref{eq:nb}, since every nonempty prefix
pays for its children. Now \(|u_e(x)|\le\|x\|_\infty/(1-s_+)\).
The row of a pinned site vanishes. The spectral radius bound on
\(\Sigma B\) applies to both symmetric products formed with square
roots. Finally the bound holds under every additional field, so
integrating the covariance twice along \(B^{1/2}w\) bounds the centred
log moment generating function by \(K_0\|w\|^2/2\). Optimising the
entropy variational inequality over \(w\) gives the last claim.
\end{proof}

\subsection{An exterior with a spectral gap}

Let \(D(\nu\Vert\mu)=\HH(\nu)\) and
\(A_i(\nu)=\E_\nu D(\nu(\sigma_i\mid\sigma_{-i})\Vert
\mu(\sigma_i\mid\sigma_{-i}))\). A single draw with probabilities \(p\)
reduces \(\HH\) by at least \(\sum_i p_i A_i\), by the chain rule and
convexity. Write \(D_X=\sum_{i\in X}A_i\).

\begin{lemma}\label{lem:outside}
Under \eqref{eq:nb}, if \(B\succeq\delta I\) for fixed \(\delta>0\),
then for every field
\[
        \HH(\nu)\le \exp(2b_0 K_0/\delta)\, D_V,\qquad
        b_0=\max_i\sum_j|J_{ij}|.
\]
\end{lemma}
\begin{proof}
We detail the Gaussian observation argument underlying the localisation
inequality of Chen and Eldan \cite{CE,CCYZ} to specify the covariance
normalisation. Use the symmetric, zero-diagonal interaction matrix
\(J\), with exponent \(\sigma^\top J\sigma/2+h^\top\sigma\).
Put \(Q=J+b_0I\succeq0\), so \(\|Q\|\le2b_0\). Observe
\(Y_s=\sqrt s\,Q^{1/2}\sigma+Z\), with \(Z\) independent standard
normal, under both laws. Let \(\xi_y,\pi_y\) be the two posterior
laws given \(Y_s=y\) and
\[
 F(s)=\HH(\nu)-D(\nu_{Y_s}\Vert\mu_{Y_s})
     =\E_{\nu_{Y_s}}D(\xi_y\Vert\pi_y).
\]
Then
\[
 -F'(s)=\tfrac12\E_{\nu_{Y_s}}
  \|Q^{1/2}(\E_{\xi_y}\sigma-\E_{\pi_y}\sigma)\|^2 .
\]
Indeed rescaling the observations gives noise variance \(v=1/s\).
For the two densities \(f,g\) the heat equation and integration
by parts give \(\partial_v D(f\Vert g)=-\int f|\nabla\log(f/g)|^2/2\).
The score difference is the difference of posterior signal means
divided by \(v\). All densities are finite Gaussian mixtures, so
the differentiations on compact positive variance intervals have
Gaussian tails with polynomial factors. Continuity at \(s=0\)
follows by dominated convergence.

The reference posterior has interaction \((1-s)J\) up to a diagonal
shift. For \(0\le s\le1\) its magnitudes still obey \eqref{eq:nb}
with the original signs and weights. Proposition~\ref{prop:cov}
under arbitrary further fields bounds the squared mean difference
by \(2(K_0/\delta)D(\xi_y\Vert\pi_y)\). Thus
\(-F'(s)\le\|Q\|(K_0/\delta) F(s)\).
At \(s=1\) the reference posterior is a product. Tensorise there and
average. Given \(\sigma_{-i}\), applying the entropy chain rule to
\((Y_1,\sigma_i)\) in the two orders bounds the average posterior
conditional entropy at \(i\) by its original value \(A_i\). Hence
\(F(1)\le D_V\). Integration from \(F(0)=\HH(\nu)\) proves the lemma.
\end{proof}

\subsection{The ferromagnetic input}
We state precisely the results we use from \cite{LYG}. In a zero-field
ferromagnet satisfying \eqref{eq:nb} with \(s_e\ge s_->0\), let
\(\Sigma\) be the covariance, \(S_{ij}\) the sum of \(\prod_{e\in\gamma}t_e\)
over vertex-simple paths from \(i\) to \(j\) including the empty path,
and \(V_0=\Var(\sum_i\sigma_i)\) on \(m\) sites.
By \cite[Proposition 2.1 and Theorem 3.1]{LYG},
\begin{equation}\label{eq:prior}
 \one^\top S\one\asymp V_0\lesssim m^{3/2},\qquad
 \HH(\nu)\lesssim\sum_i\min\{w_i A_i(\nu),A_i(\nu)^{2/3}\}
 \quad(\diag(w)\succeq\Sigma).
\end{equation}
These statements use the non-backtracking hypothesis
\cite[(1.7)]{LYG}, with no lower bound on actual positive couplings.
We will also use the more detailed estimates in Sections 2 and 7 of
that paper in Sections~\ref{sec:lower} and~\ref{sec:walks} below.
We invoke this input only on zero-field ferromagnets.

\section{From a low direction to update frequencies}\label{sec:allocation}

For \(s_e=1/(d-1)\), condition \eqref{eq:nb} holds with \(r_e=1\).
On any induced subgraph \(X\), using only internal edges gives
\begin{equation}\label{eq:lap}
 B_X=\frac{d-1}{d(d-2)}L_X^\eps+
             \diag_{i\in X}(1-\deg_X(i)/d).
\end{equation}
On the full graph the last term vanishes.

\begin{lemma}\label{lem:detect}
Under Theorem~\ref{thm:one} the rule \eqref{eq:p} satisfies, with
probability at least \(1-n^{-a}\),
\[
 p_i\ge1/(2n)\quad\text{for every }i,\qquad
 p_i\gtrsim1/m\quad\text{for all but }O(1)\text{ sites in }U .
\]
\end{lemma}
\begin{proof}
Let \(z_i=\eta_i/\sqrt m\) on \(U\), zero elsewhere, for a reversal
as in the hypotheses. Its signed Laplacian energy is at most \(5b/m\).
For a unit \(x\) of energy \(q\), the exterior gap and the internal
ordinary gap imply
\[
 \|x_F\|^2\le q/\gamma,\qquad
 \sum_U (|x_i|-\overline{|x|}_U)^2\le q/\gamma,\qquad
 \max_U |x_i|^2\le2/m+2q/\gamma .
\]
Here \(\big||x_i|-|x_j|\big|\le|x_i-\eps_{ij}x_j|\). Reversing on
\(U\), its ordinary energy increases by at most \(4b\max_U |x_i|^2\).
A second application of the gap gives
\(\|x-\ip zx z\|^2\lesssim q+1/m\), where \(\ip zx\) denotes the
inner product. Thus for large enough \(m\) the second eigenvalue is
bounded below and the first unit eigenvector \(v\) satisfies
\(\min_\pm\|v\pm z\|^2\lesssim1/m\).
The eigenvalues of \(P\) lie in \([0,1]\) and the ratio of the second
to the first is bounded away from one. With probability \(1-n^{-a}\)
the starting normal has norm at most \(n^{a+2}\) and absolute projection
on \(v\) at least \(n^{-a-2}\), up to fixed factors. Thus after the
stated iterations \(y\) is within \(n^{-2}\) of \(v\) up to sign.
Only \(O(1)\) sites of \(U\) can have \(|y_i|<1/(2\sqrt m)\).
For bounded \(m\) take all of \(U\) as exceptions.
\end{proof}

\subsection{Entropy on the two sides of the cut}
Let \(\mu_U^+\) be the free positive reference law defining \(k\).
In the coordinates reversed on \(U\), let
\(\mu_0=\mu_U^+\otimes\mu_F\), with the actual free law on \(F\).
The oscillation of the removed terms in the log density is bounded
by a constant depending only on the degree and the bounds in the
hypotheses. In particular \(c\le d\mu/d\mu_0\le C\). This also compares
variances by minimising over constants.

Write \(\Sigma_U\) for the covariance of \(\mu_U^+\).
The positive version of \eqref{eq:lap} has second eigenvalue at least
a constant, and the constant unit vector has energy \(O(1/m)\).
Consequently a nonnegative bottom unit eigenvector \(e\) has
\(\ip e{\one/\sqrt m}\gtrsim1\), using nonnegativity also for bounded
\(m\). By Proposition~\ref{prop:cov},
\(\|\Sigma_U^{1/2}(I-ee^\top)\|\lesssim1\).
Decomposing \(\one/\sqrt m\) and using
\(\|\Sigma_U^{1/2}\one/\sqrt m\|=\sqrt k\) gives
\(\|\Sigma_U\|\lesssim k\), where \(k\ge1\) by positivity of the
correlations.

For any exception set \(E_0\subset U\) of bounded size, put
\(G_0=U\setminus E_0\). The principal covariance on \(E_0\) has
operator norm at most its trace \(|E_0|\). Splitting a linear
statistic in two and bounding its variance by twice the sum of
the variances yields
\(\Sigma_U\preceq C\diag(\one_{E_0}+k\one_{G_0})\).
Apply \eqref{eq:prior} on \(U\), and Lemma~\ref{lem:outside}
on \(F\) by \eqref{eq:lap}. We obtain
\begin{equation}\label{eq:two}
   \HH(\nu)\lesssim D_{F\cup E_0}
                  +\min\{kD_{G_0},m^{1/3}D_{G_0}^{2/3}\}.
\end{equation}
Here is the transfer in detail. On the product, tensorise across
the cut, condition on the exterior of each factor and average.
Concavity permits averaging the power \(2/3\) and summing it over
\(G_0\). For a nonnegative density \(f\), use the homogeneous
entropy
\[
 \operatorname{Ent}_{\pi}(f)
   =\inf_{c>0}\E_\pi[f\log(f/c)-f+c].
\]
Allowing \(c\) to be any positive function of all sites except \(i\)
gives the homogeneous conditional entropy at \(i\). The integrand
is nonnegative, so the density ratio compares both infima using
the same \(f=d\nu/d\mu\) on both sides. Its \(\mu_0\)-mass is bounded
above and below. Homogenising the power term multiplies it by
this mass to the power \(1/3\), a bounded factor. This proves
\eqref{eq:two} for the true signed law.

\begin{corollary}\label{cor:cost}
If \(p_i\gtrsim1/n\) everywhere and \(p_i\gtrsim1/s\) on \(G_0\),
then
\[
        T(p)\lesssim n\log(2n)+s k\ell,\qquad
        \trel(p)\lesssim n+s k.
\]
\end{corollary}
\begin{proof}
While \(h<\HH\le2h\), either \(D_{F\cup E_0}\gtrsim h\) or
\(D_{G_0}\gtrsim\max\{h/k,h^{3/2}/\sqrt m\}\).
Thus the cost of this level is
\[
 O\left(n+s k\min\{1,\sqrt{m/(hk^2)}\}\right).
\]
For arbitrary fields first take \(C n\log(2n)\) steps, so every site
has been chosen with probability at least \(7/8\), jointly. For each
successful word, look at the last update of each site in chronological
order. Its conditional probability of any prescribed value is at most
\(e^{2b_0}\) times that under the product law with the same fields
and no interactions. Multiplying along these times bounds the mass
of each final configuration by \(e^{2nb_0}\) times its product mass.
The product and target have density ratio at most \(e^{O(nb_0)}\).
The successful mixture thus has entropy \(O(n)\). Sum dyadic levels
down to \(1/32\) and use Pinsker, allowing \(1/8\) for failure.
The linear part of \eqref{eq:two}, expanded at density \(1+\varepsilon f\)
for centred \(f\), gives the Poincar\'e bound.
\end{proof}

Take \(s=m\) in Lemma~\ref{lem:detect} and \(s=n\) for the uniform
scan. This proves the upper bounds in Theorem~\ref{thm:one}.
For the relaxation lower bound, testing the least frequently updated
spin costs at least \(n\) in inverse gap. The reversed sum on \(U\)
has variance comparable to \(mk\), and its Dirichlet form is at most
\(p(U)\) since an update changes just one conditional spin. This
proves \eqref{eq:rel}. The same tests in the proof of
Lemma~\ref{lem:budget} give total variation lower bounds of order
\(n\) and \(mk/p(U)\) for fixed independent selection. The remaining
logarithms are treated in Section~\ref{sec:lower}.

\subsection{Comparison with a designer given the covariance}
\label{sec:population}
For the population spin covariance \(S\), write \(Q=S^{-1}\). The
single-site pseudo-spectral gap of Chimisov, \L atuszy\'nski and
Roberts \cite[eqs.~(7)--(10)]{CLR} is
\[
 \gamma_S(p)=\lambda_{\min}\big(\diag(p_i/Q_{ii})Q\big).
\]
The next comparison allows the designer optimising this criterion
to know every entry of \(S\).

\begin{corollary}\label{cor:pseudo}
Under Theorem~\ref{thm:one}, on the same success event, the signed
scan \(p^{\mathrm{s}}\) of \eqref{eq:p} satisfies
\[
 \inf_p\gamma_S(p)^{-1}\asymp\gamma_S(p^{\mathrm{s}})^{-1}
 \asymp\trel(p^{\mathrm{s}})\asymp n+mk .
\]
Every constant-factor maximiser of \(\gamma_S\) assigns probability
at least a constant times \(mk/(n+mk)\) to \(U\).
\end{corollary}
\begin{proof}
Full support gives \(S\succ0\). By the Schur complement,
\(1/Q_{ii}\) is the least mean squared error of predicting spin \(i\)
by an affine function of the other spins. Allowing all predictors
or only constants gives
\[
 \E\Var(\sigma_i\mid\sigma_{-i})\le 1/Q_{ii}\le S_{ii}\le1.
\]
The Dirichlet form on \(a^\top\sigma\) is the sum of the left sides
weighted by \(p_i a_i^2\). Using the first inequality and symmetrising
the eigenvalue problem by \(S^{-1/2}\) gives
\[
 \trel(p)\ \ge\
 \max_{a\ne0}\frac{a^\top Sa}{\sum_i p_i a_i^2/Q_{ii}}
 =\gamma_S(p)^{-1}.
\]
A coordinate vector gives a lower bound \(S_{ii}Q_{ii}/p_i\ge1/p_i\).
The reversed sum used above gives a lower bound of order \(mk/p(U)\).
Together these give \(\gamma_S(p)^{-1}\gtrsim n+mk/p(U)\).
Use \eqref{eq:rel} for \(p^{\mathrm{s}}\) to conclude.
\end{proof}

In Theorem~\ref{thm:information}, \(mk\asymp m^{3/2}\) dominates \(n\).
Both criteria therefore require a constant share on the aligned module.
The converse, a mixing guarantee for every pseudo-gap maximiser,
does not follow.

\section{One graph and many possible locations}\label{sec:construction}

We use random graph covers to prove that a suitable module exists.
Once it has been chosen, the graph is fixed for every placement and
throughout sampling.

\begin{lemma}\label{lem:piece}
For each sufficiently large multiple \(m\) of four there is a connected
simple module \(H\) on \(m\) vertices with two degree-two ports and all
other degrees three, such that, writing \(D,A\) for its degree and
adjacency matrices,
\[
 \lambda_2(D-A)\gtrsim1,\qquad D+A\succeq cI,\qquad
 \Var_{H,+}\left(\sum_i\sigma_i\right)\asymp m^{3/2}.
\]
The variance uses zero field and \(\tanh J=1/2\).
\end{lemma}
\begin{proof}
Take a uniform \(M=m/4\) sheeted lift of the complete graph on four
vertices by independent uniform matchings. Align the sheets along a
star, leaving three independent uniform permutations.

First we check edge expansion. Suppose a set of size \(s\le2M\)
has boundary at most \(\delta s\). If \(A_0\) is its set of sheets
at the centre, each leaf set differs from \(A_0\) in at most
\(\delta s\) sheets. Thus \(a=|A_0|\) satisfies
\(|a-s/4|\le\delta s\), and each remaining permutation obeys
\(|\pi A_0\triangle A_0|\le3\delta s\).
For \(\delta\) small we have \(1\le a\le5M/8\) and
\(3\delta s\le16\delta a\). Using just two permutations and taking
a union bound over \(A_0\) gives at most
\[
 \sum_{a=1}^{\lfloor5M/8\rfloor}
 \binom Ma^{-1}\left(\sum_{i\le16\delta a}\binom Mi\right)^2=o(1).
\]
Indeed, writing \(u=16\delta\), each summand is at most
\([(a/M)^{1-2u}(e/u)^{2u}]^a\). Take \(u\) small so that the bracket
is uniformly less than one, and use convergence to zero at fixed \(a\).

Second, with high probability every two-colouring leaves at least
\(\eta M\) monochromatic edges for a small fixed \(\eta>0\).
Otherwise, for the first colour set \(A_0\) at the centre, the leaf
sets are within \(\eta M\) of \(A_0^c\) and
\(|\pi A_0\triangle A_0^c|\le3\eta M\) for all three permutations.
Now \(|2a-M|\le3\eta M\). The analogous union bound is
\[
 \sum_{|2a-M|\le3\eta M}
 \binom Ma^{-2}\left(\sum_{i\le3\eta M}\binom Mi\right)^3,
\]
exponentially small by the same binomial bounds.

Finally expose the original matchings along a uniform non-backtracking
walk with uniform start. Prior to a first revisit its next pair is
unexposed. The probability of a revisit by time \(l\) is at most
\(\sum_{i<l}(i+1)/(M-i)\), jointly over graph and walk. For
\(l=\lfloor c_1\sqrt M\rfloor\) with small \(c_1>0\), at least
half of the lifts have conditional survival probability at least
\(3/4\). Choose such a lift with the two preceding properties.
At each positive length up to \(l\), the total weight of oriented
simple paths equals \(3m/2\) times the survival probability.
Equation~\eqref{eq:prior} gives the asserted variance before deletion.

Delete one edge. It lies in a lift of a base cycle, so connectivity
persists. A boundary loses at most one edge, and connectivity handles
bounded set sizes. The variance comparison follows from bounded density
ratios. For clarity, expansion gives the ordinary gap by applying the
boundary inequality to the level sets of \(f^2\) for either nonnegative
part of a function centred at a median. For such a part,
\[
 c\sum f_i^2\le\sum_{ij\in E}|f_i^2-f_j^2|
 \le\left(6\sum f_i^2\sum_{ij\in E}(f_i-f_j)^2\right)^{1/2}.
\]
Sum over both parts. If a unit \(x\) had
\(\sum_{ij\in E}(x_i+x_j)^2=o(1)\) along a subsequence, the gap would
give \(\sum_i(|x_i|-\overline{|x|})^2=o(1)\). All but \(o(m)\)
entries would have magnitude at least \(1/(2\sqrt m)\).
Colour by sign. Linearly many monochromatic edges have both ends
outside this exceptional set, each contributing at least \(1/m\).
This contradiction proves the signed gap.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:information}]
Use \(K\) identical copies, joining the second port of each to the
first port of the next, cyclically. For member \(j\) make exactly
the internal edges in module \(j\) positive. The calculation in
Section~\ref{sec:information} gives the asserted influence matrix.
One may reverse spins separately in every member to make all edges
of a common spanning tree positive. The remaining signs then record
cycle products.

Cutting the two edges out of module \(j\) changes the density by
a factor between \(e^{-4|J|}\) and \(e^{4|J|}\).
Its magnetisation therefore has variance \(\asymp m^{3/2}\).
Lemma~\ref{lem:budget} gives the lower bound since
\(m^{3/2}\asymp n\log n\). For the uniform scan, length \(T\)
gives only \(T/K\) expected visits to the relevant module. The
individual lower bound follows from the same proof.

The signed Laplacian of the exterior dominates the direct sum of
\(D+A\) over its modules, since intermodule edges add nonnegative
forms. Theorem~\ref{thm:one} thus applies with \(k\asymp\sqrt m\)
and \(\ell\asymp1\), and its upper bounds have already been proved.
For \(R\) reports split the indices as evenly as possible into \(R\)
groups. Report the group containing \(j\). With probability one half
choose uniformly on the whole graph, otherwise uniformly on the
reported group. If it contains \(d'\) modules, each site of module
\(j\) has probability at least \(1/(2d'm)\). Corollary~\ref{cor:cost}
with \(s=d'm\) gives \(O(n\log n+d'm^{3/2})\), as required.
When \(R=1\) this particular rule is uniform. When the designer
sees all signs, Lemma~\ref{lem:detect} gives the asserted algorithm
without a supplied partition.
\end{proof}

\begin{corollary}[Systematic sweeps]\label{cor:sweeps}
For each member of Theorem~\ref{thm:information}, a schedule made
of successive permutations of the sites needs at least
\(cK n\log n\) expected updates to reach worst-start total variation
distance \(1/4\). The permutations and the length may depend on the
signs and on advance randomness. The final sweep may be incomplete.
\end{corollary}
\begin{proof}
In any word of this form of length \(T\), the aligned module receives
at most \(m\lfloor T/n\rfloor+m\le T/K+m\) visits. The proof of
Lemma~\ref{lem:budget} requires at least \(c'm^{3/2}\) visits in
expectation for this member alone. Since \(m^{3/2}\asymp n\log n\),
the claim follows for large \(m\).
\end{proof}

\paragraph{A version with every edge antiferromagnetic.}
Take a bipartite cubic expander of size \(m\asymp(n\log n)^{2/3}\)
with one edge removed. The positive model on this module can again
have variance \(\asymp m^{3/2}\). Indeed use a lift of \(K_{3,3}\).
In the expansion argument above align along a spanning tree.
Each fibre differs from the root set by at most \(\delta s\), by
summing disagreements along its tree path. With six fibres we
get \(|a-s/6|\le\delta s\) and can use
\(u=24\delta\). Four independent permutations remain, of which
two suffice. The survival argument and deletion apply unchanged.
Join both ports to a much larger copy of the module in
Lemma~\ref{lem:piece}, choosing sizes along a sequence.
With all edges negative, reversing one side of the bipartite
module puts it in the role of \(U\). The same signed rule has time
\(\asymp n\log n\). Section~\ref{sec:walks} shows why the absolute
walk misses this module. This example compares two specific algorithms.
In Theorem~\ref{thm:information} the full class of sign-independent
designs is compared on a common graph.

\section{The time needed for magnetisation to decay}\label{sec:lower}

We prove the logarithmic lower bounds of Theorem~\ref{thm:one}.
This section also supplies the lower bound for the walk construction.
The argument makes two comparisons. First, monotonicity on a positive
reference system gives a lower process inside \(U\), regardless of
the exterior. Second, conditioning on an unusually fast path costs
entropy in both time directions.

\subsection{A conditional entropy estimate}

Throughout this subsection the system is a zero-field ferromagnet
on \(m\) vertices satisfying \eqref{eq:nb} with \(s_e\ge s_->0\).
Assume the comparison Hessian has second eigenvalue at least a fixed
positive constant and a nonnegative bottom unit vector \(e\) with
\(\ip e\one\gtrsim\sqrt m\). These properties hold on the positive
region of Theorem~\ref{thm:one} by Section~\ref{sec:allocation}.
Write \(S_0=\sum_i\sigma_i\), \(V_0=mk=\Var S_0\),
\(\kappa=\|\Sigma\|\asymp k\), and let \(\theta\) be the smallest
positive height of a zero of the uniform-field partition function
on the imaginary axis. Put \(B_0=V_0\sin^2\theta\).
With \(X=\theta^{-2/3}\), \cite[Proposition 2.1]{LYG} gives
\(X/\log(2+B_0)\lesssim\kappa\lesssim X\), hence
\begin{equation}\label{eq:zero}
 1\le B_0\lesssim m/k^2\lesssim B_0\log^3(2+B_0),\qquad
 \log(2+B_0)\asymp\log(2+m/k^2).
\end{equation}

\begin{lemma}\label{lem:coarse}
For every sufficiently large fixed \(a\), if \(k\ge C_*a\) and
\(\nu\) is supported on \(|S_0|\le4\sqrt{V_0}B_0^{3/8}\), then
\begin{equation}\label{eq:coarse}
 D(\nu\Vert\mu)\le C_a+C_1\E_\nu S_0^2/V_0
                    +(C_1 k/a)\sum_i A_i(\nu).
\end{equation}
Here \(C_*,C_1\) are independent of \(a\), and \(B_0\) may be required
to exceed an absolute threshold.
\end{lemma}

\begin{proof}
Put \(H=D(\nu\Vert\mu)\). We give details of how the accuracy of
one observation of \(S_0\) separates the coefficient \(C_1\) from the
parameter \(a\).

\paragraph{A coarse measurement.}
Let \(\omega^2=V_0/(K_1a)\) for a large fixed \(K_1\), with \(C_*\)
large enough that \(\omega^2\ge m\). For both laws observe an integer
\(Y\) drawn with weights
\[
 Q(y\mid x)\propto\exp(-(y-x/\omega)^2/2),
 \quad |y|\le\lceil m/\omega\rceil,\qquad x=S_0.
\]
The normalising sum is bounded above and below by constants and
\(\E[(Y-x/\omega)^2\mid x]\lesssim1\).
By the Lee--Yang product \cite{LY,LYG}, writing the roots as
\(e^{2{\mathrm{i}}s_j}\),
\[
 \log\E_\mu e^{hS_0}
 =\tfrac12\sum_{j=1}^m\log(1+u_j\sinh^2 h),\qquad
 u_j=\sin^{-2}s_j,\quad\sum_j u_j=V_0 .
\]
Since \(u_j\ge1\), each logarithm is at most
\(u_j\log(1+\sinh^2 h)\le u_j h^2\).
Consequently \(\E_\mu e^{S_0^2/(4V_0)}\lesssim1\) by the subgaussian
tail bound, and \(\E_\nu S_0^2\lesssim V_0(1+H)\) by entropy duality.
Comparison to the integer law proportional to \(1/(1+y^2)\) gives
Shannon entropy \(H_\nu(Y)\lesssim H+\log(2K_1 a)\).

For \(|x|\le4\sqrt{V_0}B_0^{3/8}\) we have
\[
 \mu(|S_0-x|\le4\sqrt{V_0})\ge \exp[-C(1+x^2/V_0)] .
\]
Indeed for \(|h|\le2|x|/V_0\) we have
\(\max_j u_j h^2=O(B_0^{-1/4})\). Differentiating the product twice
gives variance \((1+O(B_0^{-1/4}))V_0\) uniformly there. Choose a
field in that interval giving mean \(x\), apply Chebyshev and undo
the tilt on the displayed event. On this event the normal centres
in \(Q\) differ from \(x/\omega\) by \(O(\sqrt{K_1a})\).
Bounding \(-\log\mu_Y(y)\) using just the event, then averaging,
yields
\begin{equation}\label{eq:measure}
 D(\nu_Y\Vert\mu_Y)\lesssim 1+K_1a+\E_\nu S_0^2/V_0 .
\end{equation}

\paragraph{Residual entropy after independent reveals.}
For site reveal probabilities \(q\), let \(F(q)\) be the input
average of the conditional relative entropy given the revealed set
and spins, without \(Y\). Use the smoothing lemma
\cite[Lemma 7.1]{LYG} with \(u_i=1/\kappa,\ g_i=0\).
It gives bounded positive \(v_i\) with
\(\Sigma\preceq C\diag(1/v_i)\), bounded neighbour ratios,
\(W_l v\le C(l+1)^5 v\), and
\[
 d_f+d_{\bar f}+s_f-t_f\lesssim v_{o(f)},\qquad
 d_f=1-\sum_{f\leadsto g}s_g r_g/r_f .
\]
Here \(W_l\) sums products of the \(s_f\) over non-backtracking
walks of length \(l\), allowing revisits. Its row sums are bounded
by \(A\). Choose \(\varepsilon>0\) small and then \(\alpha>0\) sufficiently
small. For \(C_*\ge1/\alpha\) set
\[
 q_i=\min\{\alpha,\varepsilon v_i+a/k\}.
\]
We need the following consequence of the observation-speed estimate
in \cite[Proposition 7.3 and Section 7.4]{LYG},
\begin{equation}\label{eq:residual}
       F(q)\lesssim\sum_i A_i/q_i\le(k/a)\sum_i A_i .
\end{equation}

We verify the change of starting point in that argument. Start the
flow (7.10) of \cite{LYG} at \(q_i\) at time \(t=1\), with cutoff
\(\alpha\) and terminal threshold \(1-\beta\). The capped flow is
increasing in the initial value \(w_i=\varepsilon v_i+a/k\) and its
ratio to \(w_i\) is decreasing, since below the cutoff its logarithmic
growth rate is \((1-q_i)(1-40q_i^\eta)\). Thus the neighbour ratios
and polynomial walk bound persist. For the latter, sum separately
over \(w_j\le w_i\) and \(w_j>w_i\), using respectively the row sum
and the bound for \(W_l w\). At any uncapped site \(j\) the current
probability is at least \(w_j\), so the deficit bound at distance
\(l\) follows with factor \(C_\varepsilon^{l+1}\) from neighbour ratios.
These are precisely (7.6)--(7.7) of \cite{LYG} with constants
independent of \(a\). Here the capped probabilities are
\(\min\{q_i(t),\alpha\}\). In particular when \(q_i(t)\) reaches
\(\alpha\), each neighbour has probability at least a fixed
multiple of \(\alpha\). The neighbours therefore arrive at
\(\alpha\) within a bounded interval of logarithmic time. For
sufficiently small \(\beta\) they have all arrived by the time
\(q_i(t)\) reaches \(1-\beta\). The integration in Section 7.4
of \cite{LYG}, using only the upper bound on residual entropy, gives
\[
 -(tF(t))'\lesssim
      \sum_{q_i(t)\ge1-\beta}(1-q_i(t))A_i.
\]
Indeed the derivative identity (7.5) and Proposition 7.3 pay for
the first two speeds. In the last range the mean marginal
divergence at a site, counted as zero when revealed, is at most
\(C(1-q_i)(A_i+2\alpha^{-\Delta}\sum_{j\sim i}\E D_j)\),
where \(D_j\) is this marginal divergence at \(j\) and
\(\Delta\) the maximum degree. Choosing \(\beta\) small absorbs the
neighbour terms as in \cite[Section 7.4]{LYG}. Arrival at \(1-\beta\)
takes time \(T_i\lesssim1/q_i\) because the first speed takes
\(\log(\alpha/q_i)+O(1)\) in logarithmic time and the middle speed
takes bounded logarithmic time. Thereafter \(1-q_i(t)=\beta(T_i/t)^2\).
Since \(tF(t)\to0\) on each finite graph, integration proves
\eqref{eq:residual}. No comparison of \(F(q)\) to the initial entropy
from below is needed.

\paragraph{Combining the two records.}
Reveal \(Y\) first, then sites independently with probabilities
\(\lambda q_i\), \(0\le\lambda\le1\). Write \(\pi\) for the reference
law given the revealed sites and values alone, \(\xi,\tau\) for the
input and reference given both records, and
\(z=\E_\xi\sigma-\E_\tau\sigma\). All record averages use the input
law. Put \(H'=H+\log(2K_1a)\). Then
\[
 \E[D(\xi\Vert\pi)+D(\tau\Vert\pi)]
        +\E(\one^\top z)^2/\omega^2\lesssim H'.
\]
For the first divergence the chain rule bounds its average by
\(H+H_\nu(Y)\). For the second, Bayes' formula gives
\(D(\tau\Vert\pi)+\E_\tau(Y-S_0/\omega)^2/2
\le-\log\mu(Y\mid\text{site record})+O(1)\).
The input average of this cross-entropy is at most \(H+H_\nu(Y)\)
by data processing. The input mean square error is bounded directly
by the kernel. Jensen gives the bound on \(\one^\top z\).

Apply Proposition~\ref{prop:cov} twice relative to \(\pi\).
The gap off \(e\) bounds \(\E\|(I-ee^\top)z\|^2\lesssim H'\).
Using \(\ip e\one\gtrsim\sqrt m\) to recover the remaining direction
gives \(\E\|z\|^2\lesssim(1+\omega^2/m)H'\).
Also \(\E\sum_i v_i z_i^2\lesssim H'\).
Indeed, under all further fields and pins, the ferromagnetic covariance
is entrywise between zero and \(\Sigma\) by \cite[arXiv version, Corollary 1.3]{DSS}.
Testing on absolute values preserves the bound \(C\diag(1/v_i)\).
Integrate along arbitrary fields and use entropy duality again. Thus
\[
                 \E\sum_i q_i z_i^2
           \lesssim(\varepsilon+a/k+1/K_1)H'.
\]
Changing one spin changes \(\log Q\) by \(O(m/\omega^2+1)\).
The two probabilities of a free spin under \(\tau\) are therefore
bounded below uniformly, even given all other spins. The derivative
in \(\lambda\) of the divergence of both records equals
\(\sum_i q_i\E D(\xi_i\Vert\tau_i)/(1-\lambda q_i)\), with zero
terms on revealed sites. This follows by forcing one more reveal.
The binary chi-square bound thus controls it by the last display
times a fixed constant. Choose \(\varepsilon\) small, \(K_1,C_*\)
large and integrate. The added divergence is at most \(H/2+O_a(1)\).
The residual after both observations is at most \(F(q)\) by the
chain rule. Combining with \eqref{eq:measure} and
\eqref{eq:residual} and absorbing \(H/2\) proves \eqref{eq:coarse}.
\end{proof}

\subsection{Conditioning a trajectory}

Consider a heat bath with stationary law \(\pi\) on \(m\) spins and
single-site conditional probabilities bounded away from zero. At time
\(j\) choose a site \(I_j\) independently with law \(p^{(j)}\), possibly
a point mass. Let \(X_j\sim f_j\pi\) denote the unconditioned process
and \(S_j\) its spin sum at that time. Condition a length \(l\)
trajectory, including its site choices, on an event of probability
\(\exp(-L)>0\). Denote this law by \(\mathcal R\), its marginals by
\(\nu_j\) and their entropies relative to \(\pi\) by \(H_j\).
If \(\log f_0(X_0)\le h\) on the event, \(h\ge0\), then
\begin{align}
 \E_{\mathcal R}\log f_l(X_l)&\le H_l\le H_j+L,\label{eq:traj1}\\
 \E_{\mathcal R}\max_{j\le l}|S_j-S_0|^2&\le C_2 l(1+h+2L),\label{eq:traj2}\\
 \sum_{j<l}\sum_i p^{(j)}_i A_i(\nu_j)&\le C_2(h+2L).\label{eq:traj3}
\end{align}

To prove this, let \(F_j,R_j\) be the expected divergences of the
conditional transition from the stationary path transition, in the
forward and reverse directions, conditioning on the entire past or
future as appropriate. Each transition includes the choice of site.
Detailed balance holds with the site recorded. The chain rule gives
\[
 H_0+\sum F_j=H_l+\sum R_j
       =\E_{\mathcal R}\log f_0(X_0)+L\le h+L,\qquad
           \sum F_j\le L ,
\]
the last inequality by comparison with the original path law.
Starting the chain rule at \(j\) and using
\(D(\nu_l\Vert f_l\pi)\ge0\) gives \eqref{eq:traj1}.
If \(b_i\) is the stationary conditional mean of spin \(i\), then
\[
 S_{j+1}-S_j=[X_{j+1}(I_j)-b_{I_j}]-[X_j(I_j)-b_{I_j}] .
\]
The two brackets have conditional mean zero under the corresponding
stationary transitions. Under \(\mathcal R\) the second moments of
their conditional means are at most \(C F_j,C R_j\) by Pinsker.
Use Cauchy--Schwarz for sums of these means and Doob's square maximal
inequality for the bounded martingale differences in each direction.
A forward partial sum of the reverse sequence is a difference of
two reverse partial sums. This proves \eqref{eq:traj2}.

The site choices under \(\mathcal R\) may be biased. At time \(j\) let
\(M\) be the joint law of \((X_j,I_j)\) under \(\mathcal R\),
\(P_0=\nu_j\otimes p^{(j)}\), and \(Q\) the kernel refreshing just the
marked site and keeping its mark. Then
\(D(M\Vert P_0)\le F_j\) and \(D(M\Vert MQ)\le R_j\).
For the second comparison keep the site and the unchanged spins
in the reverse transition and forget the rest of the future.
The Hellinger distance satisfies
\[
 \mathfrak h(P_0,P_0Q)\le
 2\mathfrak h(P_0,M)+\mathfrak h(M,MQ)\lesssim \sqrt{F_j}+\sqrt{R_j}.
\]
The two laws on the left agree on the mark and all unmarked spins.
For their remaining binary conditional laws, relative entropy is
bounded by a constant times squared Hellinger distance, since the
reference probabilities have a fixed lower bound. Thus
\(\sum_i p^{(j)}_i A_i(\nu_j)=D(P_0\Vert P_0Q)\lesssim F_j+R_j\).
Summing proves \eqref{eq:traj3}.

\subsection{A lower process on the region}

Use the spin coordinates of Theorem~\ref{thm:one} in which only
boundedly many internal edges are negative. Call these couplings \(J'\).
Consider the positive internal model with fields
\[
 h_i^-=-|h_i|-\sum_{j\in F:\,j\sim i}|J_{ij}|
                 -2\sum_{j\in U:\,J'_{ij}<0}|J_{ij}|.
\]
Write \(\pi_-\) for this law on \(U\). Its log density differs from
that of \(\mu_U^+\) by a bounded amount since \(\sum|h_i^-|=O(1)\).
If this auxiliary configuration is below the actual one on \(U\),
its local field at each site is no higher, even on a negative edge
by the last correction. Couple updates by the same uniforms, ignoring
exterior steps for the auxiliary process. From all plus on \(U\),
the actual spins dominate the auxiliary ones at every time.
The auxiliary heat bath is monotone. Only this auxiliary process
will be censored.

Lemma~\ref{lem:coarse} holds for \(\pi_-\) with adjusted constants,
using \(V_0=mk\) and \(B_0\) from \(\mu_U^+\).
Indeed apply it to the same nonnegative density relative to the two
reference laws, normalising each time. The homogeneous entropy
comparison from Section~\ref{sec:allocation} applies also to the
additive mass and the integral of \(S_0^2\). The support is unchanged,
and the multiplicative losses are independent of \(a\).

\paragraph{Time for a change of scale.}
Suppose that \(k\) exceeds a sufficiently large constant and that
\(B_0\) is large. We show uniformly for deterministic words of
length at most \(c V_0\log B_0\) on \(U\) that from all plus,
\begin{equation}\label{eq:event}
       \Prob_{\pi_-\text{ dynamics}}(S_{\mathrm{end}}
           \ge\sqrt{V_0} B_0^{1/8})=1-o(1)
                 \quad(B_0\to\infty).
\end{equation}
Insert one independent uniform update on \(U\) before each prescribed
update. Group \(\lfloor\eta V_0\rfloor=N_0\) prescribed steps per
interval, of total length \(l=2N_0\). Within an interval let \(f_j\)
denote the actual marginal density of the augmented chain relative
to \(\pi_-\), counting time locally from the interval start.
Fix a scale \(B_0^{1/4}/4\le u\le B_0^{3/4}\).
Consider paths starting the interval with
\[
  \log f_0(X_0)\le D S_0^2/V_0,\qquad
                  \sqrt{V_0 u}\le S_0\le2\sqrt{V_0 u}.
\]
Each of the following events, including the starting condition,
has unconditional probability at most \(e^{-u}\).
\begin{enumerate}
 \item Some \(|S_j-S_0|\ge\sqrt{V_0u}/2\).
 \item No such change occurs, but \(\log f_l(X_l)>D S_l^2/V_0\).
\end{enumerate}
Indeed, otherwise apply \eqref{eq:traj1}--\eqref{eq:traj3} conditioned
on the offending event with \(L<u\) and \(h=4Du\). In the first case
\(V_0 u/4\le2C_2\eta V_0(1+4Du+2u)\).
In the second case the conditioned laws remain supported on
\(|S_j|\le(5/2)\sqrt{V_0u}\). Hence \(H_l>Du/4\) and averaging
\eqref{eq:coarse} just before the \(N_0\) uniform updates gives
\[
 \frac{Du}{4}<H_l\le u+C_a+\frac{25}4 C_1u
             +\frac{C_1 k m}{aN_0} C_2(4D+2)u .
\]
Here \eqref{eq:traj3} is essential because the conditioning also
changes the distribution of the inserted sites. Take \(D\) sufficiently
large compared with \(C_1\) and the initial density constant below,
then \(\eta\) small in terms of \(D,C_2\), then \(a\) large in terms
of these constants. Finally take \(k\ge C_*a\) and \(B_0\) large
enough to absorb \(C_a\) and the rounding of \(N_0\). Both inequalities
are impossible.

Start the augmented chain from \(\pi_-\) conditioned on
\(S_0/\sqrt{V_0}\in[B_0^{1/4},2 B_0^{1/4}]\).
The small-interval probability in Lemma~\ref{lem:coarse}, applied
at the midpoint and transferred by the bounded density ratio, gives
initial log density \(O(B_0^{1/2})\). Outside the two bad events the
density condition propagates and the magnetisation changes by a
factor in \([1/2,3/2]\). Use powers of four for \(u\), covering
\(S_0/\sqrt{V_0}\in[B_0^{1/8},B_0^{3/8}]\). For at least
\(\lfloor c'\log B_0\rfloor\) intervals, with \(c'>0\) small, the
process stays in this range except with probability
\(O((\log B_0)^2\exp(-B_0^{1/4}/4))\). These are unconditional bounds,
so we never reset the density after a success.

Start instead from all plus, which increases the probability of
the increasing terminal event. Remove the inserted updates by
censoring \cite{PW}, conditioning first on their sites. For completeness,
an increasing density relative to \(\pi_-\) remains increasing
under a heat bath by monotonicity. Omitting one update then increases
the law in stochastic order by the conditional covariance inequality
for two increasing functions of one spin. Subsequent updates preserve
this order. This also permits padding a shorter word with arbitrary
updates before comparison. We obtain \eqref{eq:event}.

\paragraph{Conclusion of the lower bound.}
Under the true equilibrium, \(\E S_0^2=O(V_0)\) by comparison with
the cut system. The terminal event has equilibrium probability
\(O(B_0^{-1/4})\). By Markov's inequality for the number of visits to
\(U\), mixing requires at least \(c m k\log B_0\) expected visits in
the above regime. When \(B_0\) is bounded, Lemma~\ref{lem:budget}
already supplies order \(mk\) visits. Use \eqref{eq:zero} to replace
the logarithm by \(\ell\).

For bounded \(k\) and for the additional \(m\log(2m)\) bound,
couple the all-plus auxiliary chain with a stationary copy \(Y\).
Conditionally on the word the latter retains law \(\pi_-\), so its
endpoint is independent of the unvisited set \(I\subset U\).
The all-plus sum dominates
\[
                  S(Y)+\sum_{i\in I}(1-Y_i).
\]
Its displayed lower bound has mean at least
\(c\E|I|-O(\sqrt{mk})\) and variance \(O(mk)\).
Indeed, given \(I\), compare second moments with the free positive
law and use nonnegative correlations. The conditional mean is
a constant plus a weighted sum of unvisited indicators with weights
in \([c,2]\). For independent draws these indicators have nonpositive
pairwise covariance. By Jensen
\(\E|I|\ge m(1-p(U)/m)^T\). For large \(m\) and
\(T p(U)\le c' m\log m\) with \(c'\) small, this is much larger
than \(m^{3/4}\gtrsim\sqrt{mk}\). Chebyshev and the stationary
second moment distinguish the laws. For bounded \(m\) use the
visit lower bound. This handles bounded \(k\) as well.

Thus \(T(p')p'(U)\gtrsim m k\ell+m\log(2m)\) for every fixed
independent scan \(p'\). Together with the least-frequent-site
test and the uniform lower bound \(\tu\gtrsim n\log(2n)\) of
Hayes and Sinclair \cite[Theorem 1.1]{HS} for bounded-degree
nonredundant dynamics, this proves Theorem~\ref{thm:one}.
All finite fields give positive mass to both values at every site.
The visit proof required only the internal spectral and overlap
conditions of Lemma~\ref{lem:coarse} and a bounded boundary and field
cost. In particular it allows many other regions in the exterior.

\section{Finding an unknown ferromagnetic region by walks}\label{sec:walks}

In the ferromagnetic case the signs are known in advance. We use
walks to choose update frequencies and prove a relaxation bound.
Under additional conditions the visit counts also predict the mixing
time. The last example in this section shows why taking absolute
values can fail when negative couplings are present.

Consider a zero-field ferromagnet. Assume \eqref{eq:nb} with
\(s_e\ge s_->0\), and use the notation of \eqref{eq:prior} on the
whole graph, with \(V_{\mathrm{all}}=\one^\top\Sigma\one\) and \(R=S\one\).

Under these conditions, \cite[Proposition B.1]{LYG} simulates walks
from every site and assigns frequencies using a survival time for
each starting point. Given the weights, its expected preprocessing
cost is \(O(V_{\mathrm{all}}\log(2n))\), and with probability at least
\(1-n^{-5}\) it yields \(T(p)=O(V_{\mathrm{all}}\log^2(2n))\).
Here each walk contributes to every site it visits. A budget of
\(O_a(n\log n)\) visits gives a constant-factor optimal relaxation time
(Proposition~\ref{prop:walk}). Under the additional one-region
assumptions of Theorem~\ref{thm:ferro}, the same counts give both
a constant-factor optimal mixing time and an estimate of its order.

Start at a uniform site. Choose a first arc with probabilities
\(t_f r_f/A\) and subsequent arcs with probabilities \(t_f r_f/r_e\)
for \(e\leadsto f\). Stop on missing mass or just before revisiting
a vertex. Each vertex visited gets one vote, including the start.
Draw independent walks until at least \(B'=\lceil C_a n\log(2n)\rceil\)
votes have been cast. Finish the last walk. From \(N\) walks and
counts \(U_i\) set
\begin{equation}\label{eq:walk}
  p_i=\frac1{2n}+\frac{U_i}{2\sum_j U_j},\qquad
  \widehat V=\frac{nB'}N,\qquad \widehat m=\left(\sum_i p_i^2\right)^{-1}.
\end{equation}
This takes \(O_a(n\log n)\) operations and \(O(n)\) storage given
the weights, by clearing visit marks only on the sites of each walk.

\begin{proposition}\label{prop:walk}
With probability at least \(1-n^{-a}\) we have
\[
 \widehat V\asymp V_{\mathrm{all}},\qquad
 p_i\asymp 1/n+R_i/V_{\mathrm{all}}\quad\text{simultaneously},\qquad
 \trel(p)\asymp\inf_{p'}\trel(p')\asymp V_{\mathrm{all}}.
\]
\end{proposition}
\begin{proof}
A prescribed nonempty simple prefix ending in arc \(e\) has conditional
probability \(w(\gamma) r_e/A\) given its start, where \(w\) is
the product of actual \(t\)'s. By reversal symmetry of path weights,
a walk hits \(i\) with probability between \(R_i/(An)\) and \(R_i/n\).
Its expected vote count \(b\) is comparable to \(V_{\mathrm{all}}/n\)
by \eqref{eq:prior}. The total lies between \(B'\) and \(B'+n\).
Since each walk contributes at most \(n\), multiplicative Chernoff
bounds at the fixed counts \(\lfloor B'/(2b)\rfloor\) and
\(\lceil 2B'/b\rceil\) place \(N\) between them except with probability
\(2e^{-c B'/n}\). At the lower count every site with
\(R_i\ge V_{\mathrm{all}}/n\) has expected hits at least \(c B'/n\).
At the upper count the mean is at most \(C B' R_i/V_{\mathrm{all}}\).
Binomial tails and a union bound give the stated comparison, with
the uniform half covering the smaller means. This argument uses
fixed counts before imposing the stopping rule.

The high-temperature expansion gives \(0\le\Sigma_{ij}\le S_{ij}\)
by removal of a simple path. Hence
\(\Sigma\preceq\diag(R)\preceq C V_{\mathrm{all}}\diag(p)\).
Linearising \eqref{eq:prior} gives the upper bound on relaxation.
The total spin tests the lower bound for every scan.
\end{proof}

\begin{theorem}\label{thm:ferro}
Suppose a region \(U\) of \(m\ge2\) sites has bounded edge boundary.
On \(U\) assume the second eigenvalue and overlap conditions of
Lemma~\ref{lem:coarse}. On the complement assume the free covariance
has bounded operator norm. Let \(mk\) be the free variance on \(U\),
\(\ell=\log(2+m/k^2)\). With the probability of
Proposition~\ref{prop:walk}, without knowing the partition,
\begin{align*}
 T(p)\asymp\topt&\asymp n\log(2n)+mk\ell,\qquad
 \tu\asymp n\log(2n)+nk\ell,\\
 \topt&\asymp n\log(2n)+\widehat V
           \log(2+\widehat m^3/\widehat V^2).
\end{align*}
The last expression estimates an order of magnitude. It gives no
numerical stopping constant.
\end{theorem}
\begin{proof}
Cutting the boundary gives \(V_{\mathrm{all}}\asymp n+mk\) and
\(\|\Sigma\|\lesssim k\) by the same overlap argument as in
Section~\ref{sec:allocation}. Let \(\chi=\Sigma_U\one\) for the free
covariance inside \(U\). Then
\[
 0\preceq\Sigma_U-\chi\chi^\top/(mk)\preceq C I .
\]
Indeed the quadratic form in \(x\) is the minimum of
\((x-c\one)^\top\Sigma_U(x-c\one)\) over \(c\). Take
\(c=\ip ex/\ip e\one\) to remove the bottom direction and apply
Proposition~\ref{prop:cov}. It follows that
\(\Sigma_U\preceq C\diag(1+\chi_i^2/k)\), by Cauchy--Schwarz.
Also \(\Sigma_U\preceq\diag(\chi)\) by nonnegative correlations.
The global covariance is dominated up to constants by the direct
sum of the two free covariances.

With \(D=\sum A_i\), \(W=\sum_{i\in U}\chi_i A_i\), apply
\eqref{eq:prior} on the full model with these two diagonal bounds.
We obtain
\[
 \HH\lesssim D+W,\qquad
 \HH\lesssim D+\sum_{U}\min\{\chi_i^2 A_i/k,A_i^{2/3}\}
        \le D+m^{1/5}k^{-2/5}W^{4/5}
\]
where the second line uses the geometric mean with exponents \(2/5\)
and \(3/5\), then H\"older. In fact each minimum is bounded by
\(k^{-2/5}(\chi_i A_i)^{4/5}\). The decay per step is at least
\(c(D/n+W/V_{\mathrm{all}})\) since \(R_i\ge\chi_i\) on \(U\).
The cost of level \(h<\HH\le2h\) is thus at most
\[
 C\left(n+V_{\mathrm{all}}\min\{1,(m/(hk^2))^{1/4}\}\right).
\]
Summation proves the first upper bound. For uniform sampling
use \(\Sigma_U\preceq CkI\), giving \eqref{eq:two} with no exceptions
and the analogous sum. The visit lower bound of Section~\ref{sec:lower}
applies with the exterior arbitrary. For the global \(n\log(2n)\)
term for every fixed scan use \cite[Lemma 3.3]{LYG}, on the full
ferromagnet.

We detail the estimate of \(\widehat m\). We claim
\begin{equation}\label{eq:pathcomp}
 f^\top S f\lesssim f^\top\Sigma f\quad(f\ge0).
\end{equation}
For a positive diagonal \(D'=\diag(d_i)\) let
\(L=\|\sqrt{D'}S\sqrt{D'}\|\) and take a nonnegative unit top
eigenvector \(y\). Give a path from \(i\) to \(j\) mass
\(y_i\sqrt{d_i}w(\gamma)\sqrt{d_j}y_j\). The total mass is \(L\).
Marking one vertex and splitting there bounds the mass integral of
\(h(\gamma)=\sum_{x\in\gamma}d_x\) by
\(y^\top\sqrt{D'}SD'S\sqrt{D'}y=L^2\).
Hence paths with \(h(\gamma)\le2L\) have mass at least \(L/2\).

Let \(W(G)\) sum the weights of even edge sets and
\(\Delta(\gamma)=\log[W(G)/W(G-V(\gamma))]\).
In the correlation expansion, retaining a path as a whole component
gives \(\Sigma_{ij}\ge\sum_{\gamma:i\to j}w(\gamma)e^{-\Delta(\gamma)}\).
For a walk started at any \(i\), the expected maximum loss
\(\Delta\) over its simple prefixes is at most \(A/2\).
Indeed, on deleting vertices successively, the log ratio for a vertex
is at most the total weight of unoriented simple cycles through it
in the remaining graph. Each even set meeting that vertex contains
such a cycle and deleting it leaves an even set. Conditional on reaching
the vertex, following either orientation of any such cycle until
the first repeat has probability at least its weight divided by \(A\)
per orientation. These closing events are disjoint over the entire
walk, giving the bound as in \cite[proof of Lemma 2.2]{LYG}.
The prefix probabilities therefore give
\[
 \sum_{\gamma:\,\mathrm{start}=i,\ h(\gamma)\le2L}
 w(\gamma)\Delta(\gamma)d_{\mathrm{end}(\gamma)}\le A^2 L ,
\]
since the sum of terminal weights along all retained prefixes is
at most \(2L\). By path reversal and
\(2y_i y_j\sqrt{d_i d_j}\le y_i^2d_j+y_j^2d_i\),
the loss integrated against retained mass is at most \(A^2 L\).
Jensen gives \(\|\sqrt{D'}\Sigma\sqrt{D'}\|\ge Le^{-2A^2}/2\).
For \(f>0\) choose \(d_i=f_i/(\Sigma f)_i\).
Then \(\diag(1/d_i)\succeq\Sigma\) by the weighted graph Laplacian
identity. This proves \eqref{eq:pathcomp}, with zero entries by
continuity.

Apply \eqref{eq:pathcomp} to \(a f+a^{-1}\one\) with \(f\ge0\),
balancing the two diagonal terms on the right. Since the entries
of \(S\) are nonnegative, \(f^\top R\lesssim
\sqrt{(f^\top\Sigma f)V_{\mathrm{all}}}\).
With \(f=R\) this gives \(\|R\|^2\lesssim k V_{\mathrm{all}}\).
If \(mk\ge n\), the reverse estimate follows from
\(\sum_U R_i\ge mk\). Thus \(\widehat m\asymp m\) in this case by
Proposition~\ref{prop:walk}. If \(mk<n\), use \(\widehat V\asymp n\)
and \(\widehat m\le n\). These cases prove the time estimate.
\end{proof}

For the all-negative example in Section~\ref{sec:construction},
the absolute walk sees a large positive module of variance
\(\asymp n^{3/2}\). By \cite[Proposition 2.1]{LYG} its whole
absolute model has \(\max_i R_i=O(\sqrt n)\) and variance
\(\asymp n^{3/2}\). Hence \eqref{eq:walk} gives \(p_i\asymp1/n\)
with high probability. The true alternating magnetisation needs
order \(m^{3/2}\) visits to the smaller module. This costs order
\(n\sqrt m\) updates, with a matching upper bound by
Corollary~\ref{cor:cost}.

\section{More than one low direction}\label{sec:several}

For varying strengths choose \(0<s_-\le s_e\le s_+<1\),
\(0<t_e\le s_e\), such that
\[
 d_i=1-\sum_{e\ni i}\frac{s_e}{1+s_e}\ge0,\qquad
 w_e=\frac{s_e}{1-s_e^2}.
\]
These hypotheses bound the degrees and imply \eqref{eq:nb} with
\(r_e=(1+s_+)/(1+s_e)\) and a suitable \(A\). The matrix used by
the algorithm is
\begin{equation}\label{eq:multi}
 x^\top Hx=
   \sum_{ij\in E}w_{ij}(x_i-\eps_{ij}x_j)^2+
                    \sum_i(d_i+\tanh^2 h_i)x_i^2 .
\end{equation}
It equals \(B+\diag(\tanh^2 h_i)\). The added diagonal penalises
large fields and is a design choice. We do not identify \(H\)
with a Hessian at a nonzero-field BP solution.

Suppose there are \(q\le r_0\) disjoint regions \(U_j\), with \(r_0\)
fixed, and a remainder \(F\). Take \(1\le r_0\le n\). In each region assume an ordinary
internal Laplacian gap at least \(\gamma>0\), at most \(b\) boundary
edges, at most \(b\) negative edges after reversal and
\(\sum_{U_j}(d_i+|h_i|)\le b\). On \(F\) suppose \(B_F\succeq\gamma I\),
recomputing the matrix from its internal edges. Empty \(F\) or
\(q=0\) is allowed. Put \(m_j=|U_j|\) and let \(m_j k_j\) be the
variance of the total spin for the free zero-field positive model
on \(U_j\) with magnitudes \(|J_e|\). Put
\(\ell_j=\log(2+m_j/k_j^2)\).

Start with an \(n\times r_0\) independent standard normal matrix and
multiply \(\lceil C_a\log(2n)\rceil\) times by \(I-H/C\), with \(C\)
larger than a fixed uniform norm bound, orthogonalising as needed.
Compress \(H\) to the resulting column space. Let \(\Pi\) project
onto the directions of this compression with eigenvalue at most
\(n^{-1/2}\), expressed back in vertex coordinates. Use
\begin{equation}\label{eq:multi-scan}
 r=\operatorname{rank}\Pi,\qquad
 p_i=\frac1{2n}+\frac{\Pi_{ii}}{2r}\quad(r>0),
 \qquad p_i=1/n\quad(r=0).
\end{equation}
For any orthonormal basis of the retained space, \(\Pi_{ii}\) is
the squared norm of row \(i\) of the basis matrix. Thus the sampling
rule of \cite[eq.~(10)]{MMY} with mixing weight \(1/2\) is independent
of the basis. A fixed-rank version retains the whole column space.

\begin{theorem}\label{thm:many}
If \(m_j/\sqrt n\to\infty\) for each region, the selected rank is
\(q\) with probability at least \(1-n^{-a}\) for all sufficiently
large \(n\). On the same event
\begin{align*}
 \trel(p)\asymp\inf_{p'}\trel(p')&\asymp n+\sum_j m_jk_j,\\
 \tu&\asymp n\log(2n)+n\sum_j k_j\ell_j,\\
 n+\sum_j m_jk_j\ell_j&\lesssim\topt\le T(p)
                \lesssim n\log(2n)+\sum_j m_jk_j\ell_j .
\end{align*}
For the fixed-rank version the time bounds hold with the same
probability assuming only \(m_j\to\infty\). For fixed \(r_0\) the
cost and storage orders of \eqref{eq:p} are unchanged.
\end{theorem}

\begin{proof}
Let \(z_j\) be the normalised reversed constant on \(U_j\) extended
by zero, and \(P_Z\) the projection onto their span. For \(Q=x^\top Hx\)
we have
\begin{equation}\label{eq:angle}
 z_j^\top H z_j\lesssim1/m_j,\qquad
 \|(I-P_Z)x\|^2\lesssim Q+\sum_j\|x_{U_j}\|^2/m_j .
\end{equation}
The first bound counts the exceptional edges, the boundary and the
diagonal. For the second use the argument with \(|x|\) in
Lemma~\ref{lem:detect} inside each region. The largest squared
entry in \(U_j\) is \(O(Q+\|x_{U_j}\|^2/m_j)\).
Upon cutting an edge \(i\in U_j,\ k\in F\), the diagonal \(d_k\)
increases by \(s_{ik}/(1+s_{ik})\). To use \(B_F\) charge this
increase via \(x_k^2\le2(x_k-\eps_{ik}x_i)^2+2x_i^2\).
This controls \(\|x_F\|^2\) and proves the second bound.

When \(q>0\), the min--max principle gives
\(\lambda_q(H)=O(1/\min m_j)\) and \(\lambda_{q+1}(H)\gtrsim1\).
For the projection \(P_*\) onto the first \(q\) directions,
\(\|(I-P_*)z_j\|^2\lesssim1/m_j\). When \(q=0\) all eigenvalues
are bounded below. To justify the numerical subspace step in exact
arithmetic, project the first \(q\) starting columns onto the low
space. In orthonormal coordinates the resulting square Gaussian
matrix has least singular value at least \(n^{-a-2}/\sqrt q\)
except with probability \(O(q n^{-a-2})\). Indeed condition each
column on the others and bound its distance from their span by
a one-dimensional small-ball estimate, then use the largest
coefficient of any unit vector. The starting matrix has norm at
most \(n^{a+2}\) except with probability \(O(n^{-2a-3})\).
Inverting the low block after iteration shows that the projection
\(P_{\mathcal S}\) onto the resulting column space satisfies
\[
 \|(I-P_{\mathcal S})P_*\|
 \le\sqrt q\,n^{2a+4}
  \left(\frac{1-\lambda_{q+1}/C}{1-\lambda_q/C}\right)^{\lceil C_a\log(2n)\rceil}
 \le n^{-2}.
\]
For automatic selection the compression therefore has \(q\)
eigenvalues \(o(n^{-1/2})\) and all remaining ones bounded below
by interlacing. For either selection, projecting \(z_j\) onto
\(\mathcal S\) incurs squared error \(O(1/m_j)\) and the projection
has energy \(O(1/m_j)\) by boundedness of \(H\). The discarded
directions in the compression have a constant gap. Hence
\(\|(I-\Pi)z_j\|^2\lesssim1/m_j\). Since
\(|(\Pi z_j)_i|\le\sqrt{\Pi_{ii}}\), all but \(O(1)\) sites in each
region get probability at least \(c/m_j\).

For the internal positive comparison on \(U_j\), the weighted
Laplacian has a constant second eigenvalue lower bound. The constant
unit vector has energy \(O(1/m_j)\), including the diagonal increments
from boundary edges. Thus the overlap condition holds. The product
of the positive internal laws and the actual free exterior law has
bounded density ratio with the reversed original law. The number
of removed or changed edges and the total field removed are bounded.
Tensorising as in \eqref{eq:two} proves
\[
 \HH\lesssim D_{F\cup E_0}+
  \sum_j\min\{k_jD_{G_j},m_j^{1/3}D_{G_j}^{2/3}\},
\]
where \(E_0\) is the union of the exceptions and \(G_j=U_j\setminus E_0\).
On each entropy level at least one term accounts for a fixed
fraction. Sum the resulting level costs of Corollary~\ref{cor:cost}
with \(s=m_j\), or \(s=n\) for the uniform scan. Linearisation gives
the relaxation bound. For its lower bound test each reversed regional
sum and add the inequalities
\(\trel(p')p'(U_j)\gtrsim m_j k_j\).
For total variation add the expected visit lower bounds in
Section~\ref{sec:lower}, using the uniform lower bound of
\cite{HS} when appropriate. The least-frequent spin supplies the
term \(n\) also when \(q=0\).
\end{proof}

\subsection{The lowest eigenvalue can select the wrong region}

\begin{proof}[Proof of Theorem~\ref{thm:two}]
For large \(j\) take three modules \(U,W,F\).
Use the module of Lemma~\ref{lem:piece} with
\(m=4\lfloor(j\log j)^{2/3}\rfloor\) sites for \(U\).
Make just one edge on a remaining cycle negative.
For \(W\) take an expanding cubic lift of \(K_4\) on \(4j\) vertices
as in that lemma before edge deletion, replace each vertex by a
triangle with the three incident edges on distinct ports, and
remove two intertriangle edges outside a spanning tree of the
contracted graph. All internal edges are positive.
Make \(F\) the analogous triangle expansion of a connected cubic
graph on \(4j\) vertices with one nonbridge intertriangle edge
removed and all remaining edges negative. Join one pair of ports
of \(W\) to those of \(U\) and the other to those of \(F\), by
positive edges. Now \(n=24j+m\). Each triangle of \(F\) forces at
least one negative edge after any reversal, and each triangle
of \(W\) at least one positive edge.

The ordinary expansion of \(W\) is uniform. A set with boundary
\(l\) before deletion splits at most \(l/2\) triangles. Rounding
them to whole triangles leaves at most \(l+3l/2\) crossing edges,
so the smaller side has size \(O(l)\). Connectivity handles the
loss of two edges as before. On each negative triangle
\(\sum_{ij}(x_i+x_j)^2\ge\sum_i x_i^2\), so \(L_F^\eps\succeq I\).
In \(W\) the positive variance is of order \(|W|\).
Indeed before deletion, from any non-backtracking history there
is a probability at least \(1/8\) of following a triangle back to
the current vertex within three steps. Thus simple-path survival
has a geometric tail in units of three steps. The upper bound
follows by summing path weights and the lower by the diagonal.
Deleting two edges preserves the order by density comparison.

Apply Theorem~\ref{thm:many} with \(k_U\asymp\sqrt m\) and
\(k_W\asymp1\). Its proof applies directly to the exact bottom
two-dimensional space. Since \(m^{3/2}\asymp n\log n\), this gives
the asserted times for two directions, the optimum, and uniform
selection.

On the other hand the constant on \(W\) gives
\(\lambda_1(3I-A^\eps)\le4/|W|\).
The internal signed Laplacian on \(U\) is at least \((c/m)I\).
Otherwise unit vectors of energy \(o(1/m)\) along a subsequence
would have absolute values uniformly \((1+o(1))/\sqrt m\), by
applying the ordinary gap to the absolute values. The negative
cycle must have a violated edge, contributing \((4+o(1))/m\).
Hence a bottom unit vector has squared mass \(O(m/n)\) on \(U\).
The one-vector scan gives this region only \(O(m/n)\) probability
and needs at least \(c n\sqrt m\) updates by the visit bound.
The uniform half gives the matching upper bound by the entropy
argument for the uniform scan.
\end{proof}

\subsection{What the uniform half protects}

For any finite Ising model let \(K_p\) be the fixed random-scan kernel.
If \(p_i\ge1/(2n)\), then \(I-K_p\succeq(I-K_{\mathrm{u}})/2\).
Thus relaxation takes at most twice the uniform relaxation time.
For a centred unit-variance observable sampled every \(s\ge1\) steps
at stationarity let \(\tau_{p,s}\) denote its asymptotic variance.
Then
\[
             \tau_{p,s}\le1+2\tau_{{\mathrm{u}},s}\le3\tau_{{\mathrm{u}},s}.
\]
Indeed on the centred space \(0\preceq K_p<I\) and the variance
is the quadratic form of \(g_s(K_p)\), where
\(g_s(x)=(1+x^s)/(1-x^s)\). Invert the Dirichlet comparison to get
\(\tau_{p,1}\le2\tau_{{\mathrm{u}},1}+1\). Use
\(g_s(x)-1\le(g_1(x)-1)/s\) by the geometric sum and
\(g_1(x)\le s g_s(x)\) by monotonicity of \(u\coth u\) with
\(x=e^{-2u}\). Apply these scalar bounds separately to the two kernels.
These factors concern relaxation and stationary averages. They do
not give factors for worst-start total variation or for running time.

\section{What the sign information buys in finite examples}
\label{sec:experiments}

Identifying the aligned module, choosing its share of updates and
drawing useful samples per second are three distinct tasks. We test
identification after hiding the original sign pattern, compute
worst-start total variation on eight sites and estimate sampling
efficiency on 1024 sites. Only the eight-site comparison directly
measures the distance used in Theorem~\ref{thm:information}.

\subsection{Moving the signs on a fixed graph}
Use the ring of Section~\ref{sec:construction}, with internal edges
positive in one module, all other edges negative, and zero field.
Generate the module by the three permutations in the proof of
Lemma~\ref{lem:piece}. Delete the first edge from the centre to
the first leaf, repeating the draw until the module is connected
and non-bipartite. We do not screen for variance or a spectral gap.
Copy this one module around the ring. Move the positive signs through
all placements, holding the wiring and random seeds for preprocessing
fixed. Here \(t=|\tanh J_e|\) is common.

The uniform and systematic controls use independent uniform sites
and increasing vertex order, respectively. In the following random scans,
half the mass is uniform. For the remaining half use the following
distributions.
\begin{itemize}
\item The absolute walk starts uniformly and continues with probability
\(2t\) at each step, choosing uniformly among non-reversing moves.
It stops before a revisit. Pool visits over complete walks until at
least \(\lceil8n\log(2n)\rceil\) visits have been recorded, and
normalise the counts.
\item The signed rule uses the squared entries in \eqref{eq:p} with
\(\lceil64\log(2n)\rceil\) iterations.
\item The message rules use the group containing the aligned module,
as in the proof of Theorem~\ref{thm:information}. An oracle reports
its exact location. This oracle supplies information, with no
optimisation of the resulting half-uniform split. With \(R\)
equal groups the aligned share is \((1+R)/(2K)\).
\end{itemize}

\begin{figure}[htbp]
\centering
\input{allocation}
\caption{Percentage of updates assigned to each module on the first
1024-site graph. A row fixes the signs. Each panel uses the same
linear colour scale from white at zero to dark teal at \(56.25\%\).
Labels round the largest entries to whole percentages. The absolute
walk uses the same distribution for all rows. The right panel
(``Location supplied'') shows the oracle scan.}
\label{fig:allocation}
\end{figure}

With \(K=8,\ m=128,\ t=1/2\), each of two batches uses four
independently generated wirings and eight placements per wiring.
The signed rule gives the aligned module strictly the largest share
in all 64 cases. The absolute walk does so in eight, once per wiring.
Figure~\ref{fig:allocation} shows the mechanism. The rows within a
wiring are paired comparisons, not independent graph samples.
These choices of \(m,K\) test localisation at fixed size and do not
test the asymptotic exponent of Theorem~\ref{thm:information}.

\subsection{A control using random spin reversals}
\label{sec:reverse}
In Figure~\ref{fig:allocation} there is a shortcut. The endpoints
of positive edges are exactly the vertices of the aligned module.
A local rule placing half its mass uniformly on these endpoints
(counting each vertex once) and half uniformly on all sites agrees
with the oracle in every placement.

To hide this shortcut, draw independent fair signs \(\eta_i\) and
replace \(\eps_{ij}\) by \(\eta_i\eps_{ij}\eta_j\). This changes
spin coordinates while preserving every cycle product and every
fixed schedule's worst-start distance. At any vertex, conditional
on its own reversal, its three new incident signs are independent
fair signs. Hence the probability of appearing in the endpoint set
is \(7/8\) in every module. This calculation concerns membership
before normalisation.

Draw 16 reversal vectors per wiring and use each for all eight
placements. The signed rule receives the transformed graph alone.
We keep its Gaussian seed fixed within a wiring, without multiplying
the start by the hidden signs. Over the \(8\times8\times16=1024\)
comparisons the signed rule gives the aligned module the unique
largest share every time, with median \(56.07\%\). The endpoint
rule does so 93 times, with 42 further ties for largest share
and median share \(12.51\%\). We count ties to tolerance \(10^{-12}\).
These are repeated presentations of 64 models on eight wirings.
The control removes one local shortcut. With the module boundaries
given, testing cycle products would still work.

\subsection{A covariance-based comparison}
\label{sec:clr}
We directly maximise the pseudo-gap \(\gamma_S\) of \cite{CLR}
defined in Section~\ref{sec:population}. We freeze the probabilities
for the entire run, leaving online adaptation outside the comparison.
For a supplied \(S\succ0\), put \(Q=S^{-1}\),
\(D=\diag(\sqrt{Q_{ii}})\) and \(G_S=DSD\).
The Rayleigh quotient in the proof of Corollary~\ref{cor:pseudo}
gives \(\gamma_S(p)\ge a>0\) exactly when \(\diag(p)\succeq aG_S\).
Thus we solve
\[
 \min_w\ \sum_i w_i \quad\text{subject to}\quad
        \diag(w)\succeq G_S,\qquad
 p_i=\frac{w_i}{\sum_j w_j}.
\]
The reciprocal of the minimum is the optimal pseudo-gap. No uniform
floor is added to this comparator. A reversal conjugates \(S\) and
\(G_S\) by \(D_\eta\), preserving the feasible set.

We use a dense logarithmic barrier. A feasible \(w\) gives an upper
bound on the minimum. A lower bound is \(\operatorname{tr}(G_S Y)\)
for any \(Y\succeq0\) with unit diagonal, by taking the trace against
the slack. We obtain \(Y\) by scaling the inverse of the positive
definite slack to unit diagonal. The ratio of lower to upper bound
is at least \(1-10^{-9}\) on eight sites and \(0.999\) on 1024 sites
in double precision. This checks optimisation for the supplied
matrix only. Sampling error in that matrix is separate.

\subsection{Worst initial states on eight sites}
Take two copies of \(K_4\) with one edge removed from each, and
join their ports as in Section~\ref{sec:construction}. Propagate all 256 initial
point masses by the heat-bath matrices in double precision. For
the covariance rule, compute \(S\) by summing over the same 256
states with their equilibrium weights. For DoGS
\cite[Algorithm 2]{MM}, we implement one complete backward pass
for each horizon, with full-state weights, \(C=tA_G\), no early exit
and exact rational scores. Break ties in favour of the next site in
the word, then the smallest index. We initialise with both independent
uniform draws and systematic order.

\begin{table}[htbp]
\centering
\caption{Total variation after 64 updates on eight sites. Each entry
takes the maximum over starting states and both placements. Smaller
is better.}
\label{tab:tv}
\begin{tabular}{@{}lrr@{}}
\toprule
Design & \(t=1/4\) & \(t=1/2\)\\
\midrule
Uniform & 0.033014 & 0.303678\\
Absolute walk & 0.035357 & 0.306666\\
Signed & 0.038926 & 0.290109\\
Covariance, population & 0.027691 & 0.290014\\
Oracle & 0.070225 & 0.311406\\
Systematic & 0.000601 & 0.171877\\
DoGS, uniform initial scan & 0.000669 & 0.999969\\
DoGS, systematic initial scan & 0.000606 & 0.999990\\
\bottomrule
\end{tabular}
\end{table}

In the contracting example \(3t<1\), both DoGS initialisations perform
well. With \(3t>1\), Proposition~\ref{prop:dogs} explains the failure.
Systematic order wins both comparisons in Table~\ref{tab:tv}.
Among the fixed independent scans shown, the population covariance
rule gives the lowest distance at both strengths. At \(t=1/4\)
it assigns \(58.1\%\) to the aligned module against \(67.1\%\) for
the signed scan. At \(t=1/2\) the shares are \(66.1\%\) and \(67.1\%\),
and the distances differ by less than \(10^{-4}\).
The oracle knows the location but uses the same split at both
strengths. With two modules it spends \(1/2+1/4=75\%\) of its updates
on the aligned one. At \(t=1/4\) this leaves just a quarter for the
other module and more than doubles the distance relative to uniform
selection. The constant DoGS words for the larger examples leave
spins frozen, so we exclude them from the sampling comparison.

\subsection{Estimation on 1024 sites}
One sweep denotes \(n\) updates. Run four chains starting alternately
all minus and all plus. Discard 1024 sweeps and record 4096 sweeps
per chain. Use each of the eight module magnetisations and
\(\sum_{ij\in E}\eps_{ij}\sigma_i\sigma_j\). For each observable take
non-overlapping blocks of \(b\) sweeps within chains and pool over
chains. Report
\[
 \widehat{\mathrm{ESS}}_b=
  \frac{16384}{\displaystyle\max_f
       \frac{b\,s^2(\text{block means of }f)}{s^2(\text{observations of }f)}} ,
\]
with sample variances. Each comparison uses the same total number of
updates. Within each batch compute the ratio to the uniform estimate
on the same wiring and placement before taking the median. For efficiency per second include one preparation, all chain
initialisations, burn-in, sampling and measurement, excluding graph
generation, compilation and file operations. Randomise the order of
methods for each input. The measurements use single-threaded
C++ on an arm64 machine with Apple Clang 21.

\begin{table}[htbp]
\centering
\caption{Update share of the aligned module and estimated effective
samples per update and per second, with \(b\) denoting block length.
Each efficiency entry is the median of 32 ratios to uniform sampling
on matched inputs. Higher ratios are better. The share is a median
probability.}
\label{tab:eff}
\small
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
& Share & \multicolumn{3}{c}{Per update} & \multicolumn{2}{c}{Per second}\\
\cmidrule(lr){2-2}\cmidrule(lr){3-5}\cmidrule(l){6-7}
& Batch 2 & Batch 1 & \multicolumn{2}{c}{Batch 2} & Batch 1 & Batch 2\\
\cmidrule(lr){4-5}
Scan & & \(b=256\) & \(b=256\) & \(b=128\) & \(b=256\) & \(b=256\)\\
\midrule
Uniform          & .125 & 1.00 & 1.00 & 1.00 & 1.00 & 1.00\\
Systematic       & .125 & 1.64 & 1.90 & 1.57 & 3.36 & 3.99\\
Absolute walk    & .125 & 0.92 & 1.06 & 1.03 & 0.64 & 0.74\\
Two groups       & .188 & 1.34 & 1.41 & 1.29 & 0.63 & 0.65\\
Four groups      & .313 & 2.27 & 2.21 & 1.82 & 1.03 & 1.03\\
Oracle           & .563 & 3.38 & 3.55 & 2.89 & 1.58 & 1.66\\
Signed           & .561 & 3.36 & 3.90 & 3.00 & 1.60 & 1.83\\
Signed, rounded  & .561 & ---  & 3.75 & 2.89 & ---  & 3.54\\
\bottomrule
\end{tabular}
\end{table}

Both batches use the alias method for nonuniform probabilities.
Batch 2 also tests a rounded signed scan with a table of \(8n\)
equally likely entries. Assign site
\(i\) first \(\lfloor8np_i\rfloor\) entries and allocate the rest by
largest fractional remainders. Since \(8np_i\ge4\), this preserves
both the uniform floor and at least \(4/5\) of each original
probability. Only batch 2 selects the implementation outside the
update loop, so we compare times within each batch.

In Table~\ref{tab:eff} more informative reports improve the per-update
estimates in both batches. The signed scan reaches a similar range to
the oracle. Its estimated gain in batch 2 falls from \(3.90\) to
\(3.00\) when the block length is halved. These finite-run estimates
for nine observables neither certify equilibration nor bound the
worst-start distance.

\subsection{Location and allocation after spin reversal}
\label{sec:pilot}
We take the first reversal of each of the 32 inputs in batch 2
and run all six scans in Table~\ref{tab:pilot} afresh. Transform the
initial states with the spins and evaluate magnetisation in module
\(U\) as \(\sum_{i\in U}\eta_i\sigma_i^{\mathrm{new}}\). The interaction
sum is invariant. The hidden signs \(\eta_i\) are used for these
comparisons only. The four nonuniform random scans use the same
alias sampler. We retain the burn-in, sample lengths and nine
observables of Table~\ref{tab:eff}.

For each input the covariance scan gets one independent uniform-scan
pilot starting from independent fair spins. Discard 1024 sweeps.
From the next \(B=16384\) sweeps estimate
\(S=B^{-1}\sum_{s=1}^B \sigma(s)\sigma(s)^\top\), using the known
zero means. All matrices passed Cholesky factorisation without
regularisation. We use the pilot only for design. The production
chains share no draws with it.

\begin{table}[!htb]
\centering
\caption{Randomly reversed models on 1024 sites. Each entry is a
median over 32 paired inputs. Share is the aligned module's update
probability. Efficiency columns are ratios to uniform. Both time
columns use \(b=256\) and include burn-in. The last also charges
preparation once, including any pilot and optimisation.}
\label{tab:pilot}
\small
\begin{tabular}{@{}lrrrrr@{}}
\toprule
& Share & \multicolumn{2}{c}{Per production update} &
 \multicolumn{2}{c}{Per second}\\
\cmidrule(lr){3-4}\cmidrule(l){5-6}
Scan & & \(b=128\) & \(b=256\) & Production & Total\\
\midrule
Uniform           & .125 & 1.00 & 1.00 & 1.00 & 1.00\\
Positive endpoints & .124 & 0.99 & 0.99 & 0.56 & 0.56\\
Systematic        & .125 & 1.51 & 1.73 & 3.54 & 3.54\\
Covariance, pilot & .363 & 2.02 & 2.39 & 1.34 & 0.26\\
Signed            & .561 & 2.97 & 3.77 & 1.86 & 1.86\\
Oracle            & .563 & 3.06 & 3.76 & 1.83 & 1.83\\
\bottomrule
\end{tabular}
\end{table}

Both signed and covariance scans identify the aligned module on
all 32 inputs. The allocation differs. For \(b=256\) the signed
scan gives more estimated effective samples per production update
on 31 inputs. The median of the 32 direct signed-to-covariance
ratios is \(1.62\), falling to \(1.51\) at \(b=128\). We compute
these ratios before taking medians.

As a sensitivity check, extend each pilot to 65536 retained sweeps,
refit and repeat the production run with the same random seeds.
The median covariance share rises from \(36.3\%\) to \(37.1\%\).
The median signed-to-covariance ratio per production update is
\(1.64\) at \(b=256\), with the signed scan ahead on 30 inputs.
Figure~\ref{fig:pilot} shows the variation between placements. These
comparisons still use estimated covariances.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=.39cm,y=1.7cm,font=\small]
\foreach \v in {1,1.5,2,2.5}{
  \draw[ink!16] (.5,\v)--(32.5,\v);
  \node[left,ink] at (.5,\v) {\v};
}
\foreach \x/\letter in {4.5/A,12.5/B,20.5/C,28.5/D}
  \node[ink] at (\x,.58) {Wiring \letter};
\foreach \x in {8.5,16.5,24.5}
  \draw[ink!28,dotted] (\x,.77)--(\x,2.55);
\draw[ink,dashed] (.5,1)--(32.5,1);
\foreach \i/\u/\v in {
  1/1.60688/1.53676,2/1.62802/1.46381,3/1.69787/1.73955,4/1.94069/2.40201,
  5/1.89461/1.73159,6/1.28709/0.97404,7/1.41001/1.33478,8/1.30068/1.18083,
  9/1.94250/1.72319,10/2.30119/1.88521,11/1.24556/1.82335,12/1.31740/0.87798,
  13/1.60015/1.75221,14/1.43745/1.08444,15/1.85504/2.06631,16/1.52183/1.15192,
  17/1.25655/1.56957,18/1.57642/1.58360,19/1.76148/2.37182,20/2.14190/2.01125,
  21/1.94449/1.80621,22/1.60316/1.62745,23/1.42002/1.70537,24/1.80495/1.83349,
  25/1.95495/1.10381,26/1.47813/1.47913,27/0.95344/1.35586,28/1.81667/2.31873,
  29/1.74884/1.44513,30/1.84423/1.66253,31/1.51620/1.32808,32/1.71619/1.78257}
{
  \draw[ink!45] (\i-.14,\u)--(\i+.14,\v);
  \fill[teal] (\i-.14,\u) circle (1.8pt);
  \draw[rust,fill=white,line width=.75pt] (\i+.14,\v) ++(-1.55pt,-1.55pt)
     rectangle ++(3.1pt,3.1pt);
}
\node[anchor=west,ink] at (.45,2.81) {Signed / covariance};
\fill[teal] (13.1,2.81) circle (1.8pt);
\node[anchor=west] at (13.5,2.81) {16\,384 pilot sweeps};
\draw[rust,fill=white,line width=.75pt] (23.3,2.81) ++(-1.55pt,-1.55pt)
    rectangle ++(3.1pt,3.1pt);
\node[anchor=west] at (23.7,2.81) {65\,536 pilot sweeps};
\end{tikzpicture}
\caption{Estimated effective samples per production update for the
signed scan divided by the same quantity for the covariance scan,
\(b=256\). Each pair uses one placement and two pilot lengths for
the covariance scan. Values below the dashed line favour the covariance scan.
Each wiring contributes eight placements.}
\label{fig:pilot}
\end{figure}

\begingroup\interlinepenalty=10000
Median setup takes \(0.52\) ms for the signed scan and \(1.03\) s
for the covariance scan (\(0.15\) s for the shorter pilot and
\(0.88\) s for the dense solver). The median signed-to-covariance
ratio per second is \(1.44\) during production and \(7.18\) with
setup charged once. The latter depends heavily on solver and run
length.\par
\endgroup

\paragraph{Systematic sweeps and the cost of choosing a site.}
\begingroup\interlinepenalty=10000
At \(b=256\), the signed scan yields \(2.14\) and \(2.21\) times as
many estimated effective samples per update as systematic order in
the two batches of Table~\ref{tab:eff}, and \(2.22\) times as many in
Table~\ref{tab:pilot}. These are medians of direct ratios on paired
inputs. Systematic order wins per second in all three comparisons.
It needs no random site draw. In batch 2 the rounded table raises
the signed scan's estimated effective samples per second relative
to uniform from \(1.83\) to \(3.54\), close to the systematic scan's
\(3.99\). The timings depend on the implementation and machine.\par
\endgroup

The asymptotic comparison concerns updates to reach equilibrium
from the worst start. In Theorem~\ref{thm:information} the cost of
ignoring signs is a worst case over placements. For systematic
sweeps, Corollary~\ref{cor:sweeps} gives a stronger conclusion on
that family. On each placement, visiting every site once per sweep
costs at least \(cK\) times as many updates as the best fixed
independent scan, even if the designer knows the signs.

\section{Scan design without a prescribed graph structure}\label{sec:open}
\begingroup\interlinepenalty=10000
On the ring in Figure~\ref{fig:ring}, moving the positive couplings
leaves the influence matrix unchanged. Theorem~\ref{thm:information}
quantifies the cost of this ambiguity for a family of such rings.
Given the signs, the designer can use a single spectral direction
to allocate updates without knowing the module boundaries.
Theorem~\ref{thm:one} explains when this works for one nearly
balanced region. In Theorem~\ref{thm:two}, a second direction
reveals a region missed by the first and brings the mixing time
back to the optimal order.\par
\endgroup

For a general signed graph, we would like to determine how many
directions to use and how to weight them when the corresponding
magnetisation variances differ.

\begin{problem}\label{prob:general}
Given any connected signed cubic graph at zero field with
\(|\tanh J_e|=1/2\), can one compute positive site probabilities \(p\)
in \(O(n\log^c(2n))\) operations for absolute constants \(c,C\), with
\(T(p)\le C\topt\) with probability at least \(1-n^{-2}\)?
The input consists of the signed adjacency lists. No partition,
gap bound or equilibrium statistics are supplied.
\end{problem}

The benchmark here is the best fixed independent scan.
Theorem~\ref{thm:information} rules out ignoring signs even with
unlimited time for computation. Theorem~\ref{thm:two} rules out
using only the bottom eigenvector in \eqref{eq:p}. Neither rules
out efficient allocation using several scales of the signed graph.

There is a separate gap under the hypotheses of Theorem~\ref{thm:one}.
The lower bound in \eqref{eq:opt} is
\(n+m\log(2m)+mk\ell\). Can its first term be strengthened to
\(n\log(2n)\) for every fixed independent scan, even with arbitrary
fields on the exterior? This would match the upper bound up to
constants. For general advance schedules a universal logarithmic
cost already fails for independent spins, where one sweep is exact.

\end{document}